\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,tikz,microtype}
\usetikzlibrary{arrows.meta,calc}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Dominating clique models: sharp degree thresholds and random graphs},pdfauthor={Obinna Okechukwu}}
\definecolor{sea}{HTML}{006965}
\definecolor{rust}{HTML}{A04416}
\definecolor{ink}{HTML}{172E42}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\EE}{\mathbb E}
\newcommand{\pr}{\mathbb P}
\newcommand{\dd}{\operatorname{deg}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\hd}{h_{\mathrm d}}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\title{Dominating clique models: sharp degree thresholds and random graphs}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In a dominating clique model the branch sets are disjoint, connected and ordered, and every vertex of each branch set has a neighbour in every earlier set. Illingworth and Wood conjectured that average degree of order $t\log t$ forces a dominating $K_t$-model and suggested that their lower bound of $(1-o(1))t\ln t$ was asymptotically tight. Gir\~ao, Norin, Tamitegama and Tan proved that $O(t\log^2 t)$ suffices.

We determine the threshold up to a factor $1+o(1)$. It is $(2+o(1))t\ln t$. Thus the order conjecture holds, but the predicted leading constant is too small. Unbalanced random bipartite graphs give the lower bound. On graphs of order $o(t\ln^2 t)$ the sharp coefficient for minimum degree is one.

We repeatedly find a connected set whose neighbourhood retains almost all the current density. The key is to separate components that must be connected from those that can be discarded at small cost. A deterministic polynomial-time algorithm achieves coefficient four and handles prescribed numbers of neighbours in each earlier branch set.

We also determine the largest order of a dominating clique model in $G(n,p)$ when $d=np\to\infty$ and $q=-\ln(1-p)=o(\ln d)$. With high probability it is
\[
 (1+o(1))\min\left\{d,\ \frac{nq}{\ln d}+\frac{\ln n}{\ln\ln n}\right\}.
\]
When $np\sim c\ln n$ the two summands contribute in the ratio $c:1$. The second comes from a sequence of rapidly shrinking branch sets that we construct in reverse order.
\end{abstract}


\section{Introduction}
An ordinary clique minor asks for one edge between each pair of branch sets. How much does it cost to make every vertex of the later set see the earlier one? For ordinary $K_t$-minors the average-degree threshold has order $t\sqrt{\ln t}$ by Kostochka~\cite{kos0,kos} and Thomason~\cite{tho}. For the stronger condition we show that the square root must be replaced by a full logarithm, and we determine the leading constant.

A dominating $K_t$-model consists of disjoint nonempty connected vertex sets
$T_1,\ldots,T_t$ in a finite simple graph. Every vertex of $T_j$ has a neighbour
in $T_i$ whenever $i<j$. Write $\hd(G)$ for the largest such $t$, with $\hd(\varnothing)=0$. Contracting
the sets gives a clique minor. The reverse implication can fail by an arbitrary
amount, as shown by subdividing every edge of a clique once~\cite[Corollary~6]{iw}.
Write $\rho(G)=e(G)/|V(G)|$ for the density of a nonempty graph. For $t\ge2$ let $a_t$ and $m_t$ be the suprema of the average and minimum degrees, respectively, of nonempty graphs with $\hd(G)<t$. Write $N_H(v)$ for the open neighbourhood of $v$. For a set $U$, its external neighbourhood consists of the vertices outside $U$ adjacent to at least one vertex of $U$. A set dominates a graph if every vertex outside the set has a neighbour in it. All logarithms are natural unless a base is indicated.

\begin{theorem}\label{main}
As $t\to\infty$, $a_t=(2+o(1))t\ln t$. More precisely, if $d=\max_{\varnothing\ne H\subseteq G}\rho(H)\to\infty$, then
\[
 \hd(G)\ge(1-o(1))d/\ln d .
\]
\end{theorem}
Illingworth and Wood~\cite[Theorem~16]{iw} adapted Mader's argument~\cite{mader} to obtain an exponential upper bound. Immediately afterwards they wrote, \lq\lq We conjecture that average degree $\Omega(t\log t)$ is enough to force a dominating $K_t$-model\textquotedblright~\cite[p.~453]{iw}. Corollary~15 of their paper gives, for every fixed $\varepsilon>0$ and all sufficiently large $t$, a graph without such a model of average degree at least $(1-\varepsilon)t\ln t$. Their abstract predicts asymptotic tightness. We confirm the order conjecture and disprove asymptotic equality with that lower bound. We use the natural-logarithm normalisation of their Corollary~15 throughout this comparison.

\begin{theorem}\label{min}
If $\delta(G)=D\to\infty$ and $|V(G)|=o(D\ln D)$, then $\hd(G)\ge(1-o(1))D/\ln D$. Consequently every graph of order $o(t\ln^2 t)$ with $\hd(G)<t$ has minimum degree at most $(1+o(1))t\ln t$. The coefficient one is sharp even in this range.
\end{theorem}
Illingworth and Wood~\cite[Proposition~19]{iw} proved the order bound for minimum degree linear in the number of vertices. The same examples witness sharpness in both our theorems. Almost all vertices lie on one side of a bipartition and have degree about $t\ln t$, but the other side contributes equally to the degree sum.

\subsection{An algorithm with prescribed demands}
For $t\ge2$ and positive integers $k_1,\ldots,k_{t-1}$ we require more generally
\begin{equation}\label{eq1}
      |N(v)\cap T_i|\ge k_i\qquad (i<j,\ v\in T_j).
\end{equation}
Put $R=\sum_{i<t}k_i$. Write $\kappa(G)$ for the maximum, over nonempty subgraphs,
of their minimum degree, with $\kappa(\varnothing)=0$.
\begin{theorem}\label{alg}
A deterministic polynomial-time algorithm finds a model satisfying \eqref{eq1} or
returns a vertex order with at most
\begin{equation}\label{eq2}
       4t\ln t+O\!\left(t(\ln t)^{2/3}+\sqrt{tR\ln t}+R\right)
\end{equation}
later neighbours at every vertex. In the second outcome the same bound holds
separately for the average degree and for $\kappa(G)$. All constants are absolute.
As $t+R\to\infty$, the extremal order for both degree parameters is $\Theta(t\ln t+R)$.
\end{theorem}
The average-degree assertion uses a direct density argument. Counting edges
from the order alone would lose a factor of two. For unit demands the error
in \eqref{eq2} is $o(t\ln t)$. Thus the algorithm gives a sufficient average degree of $(4+o(1))t\ln t$ for unit demands. The coefficient two in Theorem~\ref{main} is existential.
The sharp proof optimises a score over all induced subgraphs. The algorithm uses only a polynomial list of local comparisons. For the lower bounds, $K_R$ fails \eqref{eq1} since a vertex of $T_t$ needs $R$ distinct earlier neighbours. Thus both extremal parameters are at least $R-1$. Every demand is positive, so the examples in Proposition~\ref{bip} also apply. Taking the larger bound gives order $t\ln t+R$, including for bounded $t$ and growing $R$.

\subsection{Typical graphs}
The lower bound for Theorem~\ref{main} comes from putting almost all the vertices on one side of a bipartition. How large a model can we expect when every pair has the same chance of forming an edge? For $p=o(1)$ the answer can exceed the guarantee from the average degree by a factor tending to infinity. This happens when the final sequence of small branches accounts for most of the model. Once the remaining vertex set is small, an earlier branch need only reach that set.

The subscript in $\hd$ stands for domination. In the random graph results $d$ denotes the mean degree parameter $np$, distinct from the maximum density in Theorem~\ref{main}. An event holds with high probability if its probability tends to one as $n\to\infty$.
\begin{theorem}\label{typical}
Let $G=G(n,p)$ with independent edges and write
\[
 d=np\longrightarrow\infty,\quad q=-\ln(1-p)=o(\ln d),\qquad
 P=\frac{nq}{\ln d},\qquad T=\frac{\ln n}{\ln\ln n}.
\]
Then with probability tending to one,
\begin{equation}\label{eq12}
             \boxed{\displaystyle \hd(G)=(1+o(1))\min\{d,P+T\}.}
\end{equation}
\end{theorem}
For fixed $p\in(0,1)$, Illingworth and Wood~\cite[Theorem~11]{iw} obtained the equivalent expression $(1+o(1))n/\log_{1/(1-p)}n$. Their counting argument for the upper bound uses only the adjacency requirements. Theorem~\ref{typical} includes all $p$ bounded away from one with $np\to\infty$, and also allows $1-p=d^{-o(1)}$ tending to zero. Our suffix estimate uses connectivity in an essential way.

For instance, when $np\sim c\ln n$ for fixed $c>0$, the model has order $(c+1+o(1))T$. We also show in Section~\ref{chrom} that $\chi(G)\le(1/2+o(1))\hd(G)$ with high probability throughout the range of Theorem~\ref{typical}.

\subsection{The cost of connecting a branch set}
Gir\~ao, Norin, Tamitegama and Tan~\cite{gntt} proved that average degree $Ct(\log t)^2$ suffices. Their argument gives the conjectured order when the maximum degree is at most a constant times the average degree. We build on their method of sampling a set, joining its components and passing to a dense graph in its external neighbourhood. Indeed, if $X$ is connected, any model in that neighbourhood can be extended by putting $X$ first. The issue in general is that a vertex needed to connect two parts of a sample may carry a substantial fraction of the remaining edges.

Suppose a current graph has $n$ vertices, density $\rho$ and minimum degree at least $\rho$. Sampling at rate about $\ln d/\rho$ costs about $2n\ln d$ in degree sum. But deleting the sample reduces the number of vertices too. At density $\rho$ the deleted vertices are worth about $n\ln d$. The resulting upper bound on the expected loss is about $n\ln d$, precisely the budget for a step if we hope to obtain $d/\ln d$ branches. To retain the leading constant in this estimate we need to connect the sample at a cost of $o(n\ln d)$.

Section~\ref{examples} gives the construction and Section~\ref{small} handles small dense graphs by preserving minimum degree. In Sections~\ref{sharp}--\ref{finish}, a score depending on the number of vertices forces large external neighbourhoods. We first connect through vertices of degree at most $d^{3/2}$. Two independent parts of the sample then join most surviving pieces into much larger ones. A discarded piece costs only its excess over the target density. Section~\ref{algorithm} gives the algorithmic argument. Sections~\ref{colour} and~\ref{obst} discuss colouring and restrictions on the model. A count of edges in the last branch sets links the obstruction in Section~\ref{obst} to the random graph estimates in Sections~\ref{up}--\ref{chrom}.

\section{The unbalanced examples}\label{examples}
Illingworth and Wood~\cite[Theorem~11]{iw} count ordered partitions of a random graph to exclude large models. In a bipartite graph we need to label only the smaller side. On the other side it suffices to name one representative from each of a few late branches, as in Figure~\ref{fig:bip}. This allows a large imbalance without a prohibitive cost in the union bound.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \i in {0,1,2,3}{
 \draw[rounded corners,sea,fill=sea!5] (2*\i,0) rectangle +(1.52,.62);
 \node[below] at (2*\i+.76,0) {$B_{\the\numexpr\i+1\relax}$};
 \foreach \j in {0,1,2}\fill[sea] (2*\i+.32+.44*\j,.31) circle(2pt);}
\foreach \i in {0,1,2}{
 \foreach \j in {0,1,2,3}{
 \pgfmathsetmacro{\xx}{2*\j+.32+.44*mod(\i+\j,3)*min(1,\j)}
 \draw[ink!45] (1.27+2.5*\i,2.15)--(\xx,.31);}
 \fill[rust] (1.27+2.5*\i,2.15) circle(2.6pt);}
\node[left] at (-.12,2.15) {$A$};
\node[left] at (-.12,.31) {$B$};
\node[above] at (3.77,2.37) {representatives of later sets};
\end{tikzpicture}
\caption{Each representative must meet all four earlier parts on the smaller side. Different representatives use disjoint sets of possible edges, even when they choose the same neighbour. The remaining vertices of the large side need no labels.}\label{fig:bip}
\end{figure}
\begin{proposition}\label{bip}
For every fixed $\varepsilon\in(0,1/2)$ and all sufficiently large $t$, there is
a bipartite graph with $\hd<t$, average degree $(2-2\varepsilon+o(1))t\ln t$
and minimum degree $(1-\varepsilon+o(1))t\ln t$.
The order is $O(t\ln t(\ln\ln t)^2)$.
\end{proposition}
\begin{proof}Put $p=1/\ln\ln t$, $q=-\ln(1-p)$ and
\[
 b=\left\lfloor(1-\varepsilon)t\ln t/q\right\rfloor,\quad
 a=\lceil b/p\rceil,\quad m=\lfloor(1-\varepsilon/2)t\rfloor,\quad
 \ell=t-m-1 .
\]
Take sides $A,B$ of orders $a,b$ and choose each crossing edge independently
with probability $p$. At most one branch set of a dominating model lies entirely
in $B$, as two such sets cannot touch. The first $m$ branches give disjoint sets
$B_i=T_i\cap B$. From the remaining branches we can select $\ell$ distinct
representatives in $A$, each adjacent to every $B_i$ in the sense of having
a neighbour there. For a fixed assignment on $B$ and a fixed ordered list of distinct representatives, the tests for different pairs (representative, earlier branch) use disjoint sets of crossing edges. We require no other property of these choices. The probability that all these tests succeed is
\[
 \left(\prod_{i=1}^m(1-e^{-q|B_i|})\right)^\ell
 \le \exp\left(-\ell\sum_i e^{-q|B_i|}\right)
 \le \exp(-\ell m e^{-qb/m}),
\]
since $\sum_i |B_i|\le b$ and the arithmetic mean of the $e^{-q|B_i|}$ is at least their geometric mean. Each vertex of $B$ can be assigned an index in $\{1,\ldots,m\}$ or left unassigned. Thus there are at most
$(m+1)^b a^\ell$ choices. Their logarithm is $O(t\ln^3 t)$ since $b=O(t\ln t\ln\ln t)$ and $a=O(t\ln t(\ln\ln t)^2)$. Meanwhile
$qb/m\le(1-\varepsilon/3)\ln t$ eventually. The negative exponent has magnitude
$\Omega_\varepsilon(t^{1+\varepsilon/3})$. A union bound excludes the model
with probability tending to one.

It remains to check the degrees. For any binomial $Z$ of mean $\mu$ and $0<x<1$ we will use
\begin{equation}\label{twosided}
             \pr(|Z-\mu|\ge x\mu)\le2e^{-x^2\mu/4}.
\end{equation}
Indeed $\EE e^{y(Z-\mu)}\le\exp(\mu(e^y-1-y))\le\exp(\mu y^2)$ for $|y|\le1/2$. Apply Markov's inequality with $y=\pm x/2$. Here the smaller mean is $bp\sim(1-\varepsilon)t\ln t$ since $q\sim p$. Taking $x=t^{-1/4}$ makes the failure probability summable over the $a+b$ vertices. Hence with high probability the minimum degree is $(1+o(1))bp$ and the average degree is $(1+o(1))2abp/(a+b)$. As $a/b\to\infty$, this proves both assertions.
\end{proof}

\section{Preserving minimum degree on small graphs}\label{small}
We isolate two standard observations. The path argument goes back to Duchet and Meyniel~\cite{dm}. The sample estimate is closely related to the component bound in the almost regular case of~\cite{gntt}.
\begin{lemma}\label{comp}
If $P$ is an independent vertex sample of rate $p$ in an $n$-vertex graph of minimum degree $D$, then $G[P]$ has at most $n/(D+1)$ components in expectation. If a set $S$ dominates a graph, its pieces in each component can be joined with at most two additional vertices per merger.
\end{lemma}
\begin{proof}
A component of order $h$ contains $h$ vertices, each with at most $h-1$ sampled neighbours. Thus it contributes at least one to $\sum_{v\in P}(1+|N(v)\cap P|)^{-1}$. For a vertex of degree $a$ the expected contribution is \[
    p\,\EE\frac1{1+\operatorname{Bin}(a,p)}
    =p\int_0^1(1-p+px)^a\,dx
    =\frac{1-(1-p)^{a+1}}{a+1}.
\]
Here the bit at the vertex is independent of its neighbours' bits. Summing gives the claim.

For the second assertion, start with $S$ chosen and minimise path length between distinct chosen components in one region. If the length were at least four, the vertex two steps from the start would be unchosen and adjacent to $S$. A neighbour in the starting component shortens the route to the end. Any other such neighbour gives a route of length three to another component. Add the internal vertices and repeat.
\end{proof}

We use independent labels to control the minimum degree over many rounds.
We call all vertices taken in a round in addition to its sample \emph{auxiliary vertices}. They may have any as yet unrevealed label.
The point of the order restriction is that their total number will be $o(D)$.
\begin{proof}[Proof of Theorem~\ref{min}]
Write $n=|V(G)|$ and fix $0<\varepsilon<1/4$. Take
\[
        m=\lfloor(1-\varepsilon)D/\ln D\rfloor,\qquad
        p=(1+\varepsilon/4)\ln D/D,\qquad s_i=1-(i-1)p .
\]
Independently assign each vertex label $i$ with probability $p$ for each
$1\le i\le m$, and label $\infty$ with the remaining probability.
Then $s_{m+1}\ge3\varepsilon/4$. Set $\xi=\varepsilon^2/100$.

With high probability, simultaneously for all vertices $v$ and all
$i\le m+1$, at least $(s_i-\xi)D$ neighbours of $v$ have label at least $i$.
Indeed, fix $D$ neighbours of each vertex. Their count of labels at least $i$ is binomial of mean $s_iD$. The binomial bound \eqref{twosided} with relative error $\xi/s_i<1$ gives
failure probability at most $2e^{-\xi^2D/(4s_i)}\le 2e^{-\xi^2D/4}$ per test, and $n(m+1)$ is polynomial
in $D$. We use this event only to analyse the outcome, never to condition the
sampling.

\step{One round.}At step $i$ stop with failure if the graph currently remaining
is empty or has minimum degree below $(s_i-2\xi)D$. Otherwise reveal which
remaining vertices have label $i$. Given the history, these are independent
choices with probability $p/s_i$. The choice of any auxiliary vertices uses
only the graph and the labels revealed so far. Thus the same conditional law
holds inductively for all surviving vertices.

Add all unsampled vertices with no sampled neighbour, then connect the chosen set separately
in each current component by the mergers of Lemma~\ref{comp}. Delete all
chosen vertices and retain every other vertex. Since
$(p/s_i)(s_i-2\xi)D\ge(1+\varepsilon/8)\ln D$, at most $nD^{-1-\varepsilon/8}$
vertices are missed in conditional expectation. The initial component estimate
of Lemma~\ref{comp} bounds the conditional expected number of sample components by
$n/((s_i-2\xi)D)$. Adding the missed vertices increases that count by at most
their number. Thus the expected number of auxiliary vertices is
$O_\varepsilon(n/D)$ per round, counting a stopped round as zero.

In detail, if $M_i$ is the number missed in this round and $c_i$ is the initial number of sample components, the number of auxiliary vertices is at most $M_i+2(c_i+M_i)$. This also covers components containing no sampled vertex. After a stop we count all subsequent costs as zero.

The total expectation is $O_\varepsilon(n/\ln D)=o(D)$. With high probability
fewer than $\xi D$ auxiliary vertices are ever used. Together with the label
event this prevents any stop and guarantees a nonempty remainder after step $m$.
Indeed, immediately before the first possible stop at round $i$, every vertex of label at least $i$ is still present except for earlier auxiliary deletions. Each original vertex therefore has at least $(s_i-2\xi)D>0$ neighbours still present. This excludes both reasons for stopping. Applying the same calculation at $i=m+1$ proves nonemptiness at the end.

Pick a final vertex and use it as the last, singleton branch. In each round take
the connected chosen set from the component containing this vertex. Every later component containing that vertex is contained in the earlier one, and the chosen set dominates its entire component. Thus each such set dominates all later ones. This gives $m+1$ branches. The estimates are uniform when $n\le cD$ for each fixed $c$, since the expected total auxiliary cost divided by $D$ is then $O_\varepsilon(c/\ln D)$.

For the second assertion of Theorem~\ref{min}, if $D\ge(1+c)t\ln t$ for fixed $c>0$, the order assumption gives $n=o(D\ln D)$. For such a sequence, monotonicity of $x/\ln x$ gives
$\hd(G)\ge(1-o(1))(1+c)t\ln t/\ln((1+c)t\ln t)>t-1$. Proposition~\ref{bip} supplies sharpness.
\end{proof}

\section{A score close to density}\label{sharp}
Suppose we want to choose a first branch and then work in its external neighbourhood. Among two graphs of the same density we would prefer to start with the smaller one. Otherwise a small region with few outside neighbours might be just as dense as the whole graph. A sample could miss its boundary, leaving us with two unrelated pieces and no inexpensive way to join them. We implement this preference with a small penalty on the order.

\subsection{What one step must deliver}
Throughout Sections~\ref{sharp}--\ref{finish} fix $0<\alpha<1/40$, set $K=16/\alpha$ and take $d$ sufficiently large in terms of $\alpha$. The scale $d$ stays fixed when we pass to a smaller graph. For $x\ge1$ and nonempty $H$ put
\[
 W(x)=1-\frac{8d}{x+Kd}
       +\frac{\alpha\ln(\min\{x,d^2\})}{2\ln d},
 \qquad \Psi(H)=\frac{\rho(H)}{W(|V(H)|)} .
\]
The weight is increasing and $1-\alpha\le W(x)\le1+\alpha$, since $8/K=\alpha/2$. A loss of $\ell$ in density on passing to a nonempty subgraph therefore costs at most $\ell/(1-\alpha)$ in score. We will need both terms in $W$ to control the boundary of a set.

\begin{samepage}
\begin{proposition}[One extraction]\label{extract}
Suppose every nonempty subgraph of $G$ has density at most $d$ and the vertices of degree above $Kd$ in $G$ are independent. Let $m\ge2$ be an integer and suppose
\begin{equation}\label{reserve}
  \Psi(G)\ge6\alpha d+(1+4\alpha)m\ln d .
\end{equation}
Either $G$ contains a dominating $K_m$-model, or there is a nonempty connected set $X$ and a nonempty induced subgraph $G'$ of $G$ on vertices in the external neighbourhood of $X$ with
\[
 \Psi(G')\ge\Psi(G)-(1+4\alpha)\ln d .
\]
\end{proposition}
\end{samepage}
The second outcome preserves both graph hypotheses and gives \eqref{reserve} with $m-1$ in place of $m$. We prove the proposition over the next three sections and then initialise the iteration.

Choose a nonempty induced subgraph $H$ of $G$ maximising $\Psi$ and suppose $H$ has no dominating $K_m$-model. Write
\[
 n=|V(H)|,\quad \rho=\rho(H),\quad \Lambda=\min\{n,d^2\},
 \qquad \ell=(1+2\alpha)\ln d .
\]
All degrees and boundaries until the end of the extraction refer to $H$. From \eqref{reserve} and $W(n)\ge1-\alpha$ we have
\begin{equation}\label{rholower}
 d\ge\rho\ge \alpha d+(1+2\alpha)m\ln d .
\end{equation}
In particular $\rho>\ell$. It suffices to find a connected $X$ in $H$ and a nonempty induced graph of density at least $\rho-\ell$ in its external neighbourhood, since $\ell/(1-\alpha)\le(1+4\alpha)\ln d$.

\subsection{Two lower bounds on the boundary}
For a nonempty $U\subseteq V(H)$ write $s=|U|$, let $B$ be its external neighbourhood and put $b=|B|$. Denote the set of edges leaving $U$ by $\partial U$. For every nonempty induced subgraph $J$ of $H$,
\[
    e(J)\le |V(J)|\,\rho\, W(|V(J)|)/W(n)\le |V(J)|\,\rho .
\]
Use the weaker bound on $H-U$, interpreting its edge count as zero if it is empty. We obtain
\begin{equation}\label{incident}
    e(H[U])+|\partial U|=e(H)-e(H-U)\ge\rho s.
\end{equation}
In particular $\delta(H)\ge\rho$. All edges counted on the left lie in $H[U\cup B]$. Using the stronger bound on that graph yields
\begin{equation}\label{eqA}
  \frac{s}{s+b}\le\frac{W(s+b)}{W(n)},\qquad
  b\ge s\,\frac{W(n)-W(s+b)}{W(n)} .
\end{equation}
The latter follows by subtracting the first inequality from one and using $s+b\ge s$.

\begin{lemma}\label{expand}
For $0<s<\Lambda/8$,
\begin{equation}\label{eqB}
          b\ge\rho/2,\qquad b\ge\frac{\alpha s}{3\ln d}.
\end{equation}
\end{lemma}
\begin{proof}
\step{A bound proportional to $s$.}If $b\ge s$ the second assertion is immediate. Otherwise $s+b<\Lambda/4$, so the logarithmic term alone gives
$W(n)-W(s+b)\ge\alpha\ln 4/(2\ln d)$. Use \eqref{eqA} and $W(n)\le1+\alpha$.

\step{A bound proportional to $\rho$ when $s\ge Kd$.}Again we may take $b<s$. Now $s+b+Kd\le3s$ and $n+Kd\ge8s$. The reciprocal term gives
\[
 W(n)-W(s+b)\ge8d\left(\frac1{3s}-\frac1{8s}\right)=\frac{5d}{3s}.
\]
Thus $b\ge5d/(3(1+\alpha))\ge\rho/2$.

\step{Small sets.}When $s<Kd$, the reciprocal term need not give enough. Suppose $b<\rho/2$ and put $J=H[U\cup B]$ and $x=s+b<(K+1)d$. We first claim that the degeneracy $r$ of $J$ is less than $\rho$. Otherwise a subgraph of $J$ has minimum degree $D\ge\rho\ge\alpha d$ and order at most $(K+1)D/\alpha$. For fixed $\alpha$ this is $o(D\ln D)$ uniformly as $d\to\infty$. The uniform estimate in Section~\ref{small} with error $\alpha/2$ supplies at least
\[
 (1-\alpha/2)\frac{D}{\ln D}
 \ge (1-\alpha/2)\frac{\rho}{\ln \rho}
 \ge (1-\alpha/2)(1+2\alpha)m>m-1
\]
branches. Here $y/\ln y$ is increasing for $y>e$, and \eqref{rholower} gives $\ln\rho\le\ln d$ and $\rho\ge(1+2\alpha)m\ln d$. This contradicts the choice of $H$.

Each vertex of $U$ has all its neighbours in $J$, so $x\ge\rho+1$. In a degeneracy order each vertex has at most $r$ later neighbours and the last $r$ have at most $r-1,\ldots,0$ respectively. Hence
\[
 \rho s\le e(J)\le rx-r(r+1)/2\le \rho x-\rho^2/2 .
\]
We used \eqref{incident} and the increase of $yx-y^2/2$ for $0\le y\le x$. Substituting $x=s+b$ forces $b\ge\rho/2$, a contradiction.
\end{proof}

\subsection{Choosing the degree cutoff}
A fixed set in the lemma has probability at most $u=d^{-(1+\alpha)/2}$ of having its boundary missed by an independent sample of rate $(1+\alpha)\ln d/\rho$. The first bound in \eqref{eqB} gives this probability. The second will give a large supply of vertices to test when growing a union of components.

Consider the cost per vertex of joining components through vertices of degree up to $C$. For components of order at least a constant times $d$ the contribution from missed boundaries will be of order at most $Cu/d$. In the other direction, the fraction of vertices of degree above $C$ is at most $2d/C$. They will contribute a term of order at most $d^2u/C$ when we discard components. Equating the two expressions gives
\[
 C=d^{3/2},\qquad Cu/d=d^2u/C=d^{-\alpha/2}.
\]
We use this choice through Section~\ref{finish}, taking $d$ large enough that $Kd<C$. We must still account for smaller components and for the vertices used in making connections above $C$.

\section{Connecting through degrees up to the cutoff}\label{paths}
Write $V(x)=\{v\in V(H):\dd_H(v)\le x\}$. We will let $x$ grow from $Kd$ to $C$. The initial chosen set may include vertices of degree above $C$. At level $x$ every additional connecting vertex must belong to $V(x)$.

\subsection{Removing small components from the count}
Independently sample each vertex with probability $p=(1+\alpha)\ln d/\rho$, giving a set $P$. There could be many components of $H[V(Kd)]$ of order below $\alpha\rho/4$. For a sufficiently small component the probability of missing its boundary is small enough to charge the entire degree sum of the component on that event. This prevents a single sampled vertex in such a component from incurring a separate connection charge at every level.
 Let $Z$ be the union of components of $H[V(Kd)]$
of size below $\alpha\rho/4$ whose external neighbourhood misses $P$.
Treat their vertices as available for paths and exclude them from every
candidate remainder.
For a set $Y$ let $\mu(Y)=\sum_{v\in Y}\dd_H(v)$ and let $c(Y)$ count the components of $H[Y]$. Set
\[
 z=d^{-1-\alpha/2},\quad u=d^{-(1+\alpha)/2},\quad
 b_0=d^{-1-\alpha}+\lceil\rho\rceil p z.
\]
Thus $d b_0=o(1)$ for fixed $\alpha$.
\begin{lemma}\label{alter}
Start with $P\setminus Z$, then add every vertex outside $Z$ with no neighbour in $P\setminus Z$. Call the result $S$. Every vertex outside $S\cup Z$ has an original neighbour in $S$, and
\[
 \EE\mu(Z)\le 2dnz,\qquad \EE\mu(S\setminus P)\le 2dnb_0,
 \qquad \EE c(S)\le 2n/(\alpha d).
\]
\end{lemma}
\begin{proof}
Indeed, each small component in the definition has at least
$(1-\alpha/4)\rho$ external neighbours by minimum degree. Its probability
of being set aside is at most $d^{-(1+\alpha)(1-\alpha/4)}\le z$. This gives the first bound
by weighting the membership probabilities by degree. For the second, fix $\lceil\rho\rceil$ neighbours
of each $v$. The chance that none belongs to $P$ is at most $d^{-1-\alpha}$.
For each such neighbour $y$, membership in $P$ is independent of $y\in Z$,
since the latter tests only external bits of a fixed component, or is impossible if $y$ lies in no such component. Thus the probability of no neighbour
in $P\setminus Z$ is at most
\[
          d^{-1-\alpha}+\lceil\rho\rceil p\,d^{-1-\alpha/2}=o(1/d).
\]
Summing $\dd_H(v)$ times the respective bounds $z$ and $b_0$ and using $\sum_v\dd_H(v)=2\rho n$ proves the degree estimates. We have bounded the probability of an addition without conditioning on the realised set $Z$.

 No edge of $H[P]$ joins $P\cap Z$ to $P\setminus Z$, since every component defining $Z$ has unsampled boundary. Thus deleting $Z$ from $P$ cannot increase the number of components. Each added vertex increases the component count by at most one. Lemma~\ref{comp} gives $\EE c(S)\le n/\rho+nb_0\le 2n/(\alpha d)$.
\end{proof}

\subsection{Realising paths through the exceptional set}
A vertex of $Z$ may help join two parts of the sample even though it is unavailable for the next extraction. The estimate for $\mu(Z)$ already covers its entire degree. To avoid charging it again, we do the connectivity calculation on an auxiliary graph $H^*$ with vertex set $V(H)\setminus Z$. Put in an edge $xy$ if there is an $x,y$-path in $H$ with all internal vertices in $Z$. Fix a witnessing path for each edge, using the edge itself whenever possible. Throughout, domination still requires an edge of $H$.

\begin{lemma}[Realising the auxiliary edges]\label{owner}
For $x\ge Kd$ put $L_x=S\cup V(x)$. The components of $H^*[L_x\setminus Z]$ correspond to the components of $H[L_x]$ meeting $S$. Any auxiliary edges used at increasing levels can be realised by their witnessing paths, with internal vertices of total degree at most $\mu(Z)$, counted once. If two paths share an internal vertex, their endpoints belong to the same component by the later of the two levels.
\end{lemma}
\begin{proof}
Every vertex of $Z$ lies in $L_x$. Thus a path in the auxiliary graph expands to a walk in $H[L_x]$. Conversely a path of $H[L_x]$ with both endpoints outside $Z$ contracts to an auxiliary path by replacing each segment through $Z$ by a single edge. Every vertex of $L_x\setminus Z$ is in $S$ or has a neighbour there. This identifies exactly the components stated.

Suppose the auxiliary edges were used at levels $x\le y$. Since $L_x\subseteq L_y$, both witnessing paths lie wholly in $H[L_y]$. If they share a vertex their union is connected there, including all four endpoints. Thus for each level one can take the union of the paths used so far in each component. No internal vertex is needed in two different components at that level. The components only coalesce as levels increase, so the same assertion holds at the final level. The internal vertices used form a subset of $Z$. This proves the degree bound. See Figure~\ref{shortcut}.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=.75cm,font=\small]
\fill[ink!7,rounded corners] (1.05,-1.18) rectangle (6.95,1.18);
\node at (4,1.58) {vertices in $Z$};
\draw[sea,line width=1.4pt] (0,.85)--(2,.85)--(4,0)--(6,.85)--(8,.85);
\draw[rust,line width=1.4pt,dashed] (0,-.85)--(2,-.85)--(4,0)--(6,-.85)--(8,-.85);
\foreach \x in {0,2,6,8}\foreach \y in {-.85,.85}\fill[ink] (\x,\y) circle(2.5pt);
\fill[ink] (4,0) circle(2.7pt);
\node[left,sea] at (0,.85) {earlier};
\node[left,rust] at (0,-.85) {later};
\end{tikzpicture}
\caption{The earlier path is still present when the later one uses its middle vertex. At that level all four endpoints lie in one component of the original graph, even if the auxiliary calculation chose the two shortcuts separately.}\label{shortcut}
\end{figure}
\subsection{The cost below the cutoff}
Start at $r_0=Kd$ and set $r_{j+1}=\min(2r_j,C)$ until the first index $a$ with $r_a\ge\min(n,C)$. Thus $V(r_a)=V(C)$, even when $a=0$. Let $q_j$ count the components of $H[L_{r_j}]$ meeting $S$.

\begin{lemma}\label{join}
In every component of $H[S\cup V(C)]$ meeting $S$ we can choose a connected set, called its \emph{core}, containing all its vertices of $S$. The total degree of the chosen vertices outside $S\cup Z$ is at most
\begin{equation}\label{joincost}
   2Kd\,c(S)+4\sum_{j<a}r_j q_j .
\end{equation}
\end{lemma}
\begin{proof}
Initially only $S$ is chosen. At level $r_j$ work in $H^*[L_{r_j}\setminus Z]$, retaining every vertex previously chosen. Each unchosen vertex has a neighbour in $S$ by an edge of $H$. Join the chosen pieces within each component by Lemma~\ref{comp}. All new vertices belong to $V(r_j)$, since vertices present above this degree already belong to $S$.

At the first level the chosen pieces number at most $c(S)$, since every original edge on $S$ is still present. Each merger adds at most two vertices of degree at most $Kd$. After level $j$ there is one connected chosen piece in each of the $q_j$ components. When the next level opens, all chosen pieces persist and every component still contains some vertex of $S$. Thus at most $q_j$ mergers are needed, each costing at most $2r_{j+1}\le4r_j$. This proves \eqref{joincost}.

Finally take a spanning tree of each connected chosen piece in the auxiliary graph and expand its edges by Lemma~\ref{owner}. The resulting cores are connected in $H$ and lie in distinct components. The only additional vertices are in $Z$. Any remaining vertex of the component outside $Z$ has an original edge to the core because its neighbour in $S$ belongs to the same component.
\end{proof}

The first term of \eqref{joincost} has expectation at most $4Kn/\alpha$ by Lemma~\ref{alter}. To estimate the sum, distinguish a component already containing a chosen vertex above the current degree threshold from one that has no such vertex.

\begin{lemma}[Marking above a threshold]\label{mark}
Let $A_j$ count components meeting $S\setminus V(r_j)$. Over the levels before the last, $\sum_j r_j A_j\le2n$.
\end{lemma}
\begin{proof}
Order the vertices by increasing degree, breaking ties once. Mark the last vertex in each counted component. It belongs to $S$ and has degree above $r_j$, so every neighbour lies in $V(Kd)$. Distinct marks have disjoint neighbourhoods, even at different levels. If two shared a neighbour, then at the level where the lower ranked vertex was marked, the higher ranked vertex would be present in $S$, joined to it via that neighbour, even if the neighbour belongs to $Z$. The lower ranked vertex could not have been marked. For each marked vertex the thresholds before the last at which it is marked have sum at most twice its degree. Summing proves the result.
\end{proof}
\begin{lemma}\label{unmarked}
The expected value of the second term in \eqref{joincost} is at most
$(72+32\alpha^{-2}d^{-\alpha/2})n$.
\end{lemma}
\begin{proof}
Consider one of the $q_j-A_j$ unmarked components. It is a whole component $U$ of the fixed graph $H[V(r_j)]$ and its external neighbourhood misses $S$. All its external neighbours have degree above $r_j\ge Kd$, so none belong to $Z$. Thus that neighbourhood also misses $P$.

We claim $|U|\ge\alpha\rho/4$. Otherwise $U$ cannot contain a vertex of degree above $Kd$, since all its more than $Kd$ neighbours would lie in $V(Kd)$ and hence in $U$. It would then be a whole component of $H[V(Kd)]$ with unsampled boundary, so $U\subseteq Z$. This contradicts $U\cap S\ne\varnothing$.

There are at most $8n/\Lambda$ components of order at least $\Lambda/8$. Among the fixed components of intermediate order $\alpha\rho/4\le |U|<\Lambda/8$ there are at most $4n/(\alpha\rho)$ possibilities, each with miss probability at most $u$ by \eqref{eqB}. We only used a necessary condition for being unmarked, so no conditioning on $S$ occurs. Since
$\sum_{j<a}r_j\le 2\min(n,C)\le 2\Lambda$,
\[
 \EE\sum_{j<a}r_j(q_j-A_j)
 \le \frac{8n}{\Lambda}\,2\Lambda+\frac{4nu}{\alpha\rho}\,2C
 \le 16n+8\alpha^{-2}d^{-\alpha/2}n .
\]
The two terms use different bounds for the same geometric sum. Add the $2n$ from Lemma~\ref{mark} and multiply by four.
\end{proof}

\section{From blocks to a dense remainder}\label{finish}
\subsection{Two rounds of sampling}\label{rounds}
Call the components of $H[V(C)]$ \emph{blocks}, and call vertices of degree above $C$ \emph{high}. The blocks are determined before sampling. The graph $H[S\cup V(C)]$ is obtained from these blocks by inserting the high vertices in $S$, with all their incident edges. Each high vertex has all its neighbours in $V(Kd)$.

Keep every component containing an inserted vertex. Of the remaining components, each a single block, keep precisely those of order at least $\Lambda/8$. A block is \emph{kept} if its component is kept. Every kept component has a core by Lemma~\ref{join}. Indeed a component missing $S$ lies entirely in $Z$ and hence in one component defining $Z$, so has order below $\alpha\rho/4<\Lambda/8$. For the last inequality use $\rho\le\min(n,d)\le\Lambda$.

Paying as much as $\Lambda$ for each kept component would suffice to finish the connections. A large component pays for itself by its order. For the others we use that an inserted vertex already reaches more than $C$ vertices and that the original sample offers two chances to reach many more.

\begin{lemma}\label{grow}
The number $Q$ of kept components satisfies
\[
  \EE Q\le8n/\Lambda+2n\exp(-\alpha\sqrt d/144)\le9n/\Lambda .
\]
\end{lemma}
\begin{proof}
Generate $P$ as $P_1\cup P_2$ with independent samples of rate
$\theta=1-\sqrt{1-p}\ge p/2$. This is a representation of the original sample. We make no additional selections. Fix a high vertex $v$ before either round and let $U_0$ be the union of the blocks it touches. Thus $|U_0|>C$. To form $U_j$ from $U_{j-1}$ for $j=1,2$, adjoin all blocks touched by any high vertex in $P_j$ that has a neighbour in $U_{j-1}$.

If $v\in S$, every block reached in this way lies in the component of $v$ in $H[S\cup V(C)]$, since every high vertex in $P$ belongs to $S$. This implication is deterministic. We now bound the probability of failing to grow for fixed $v$, leaving the event $v\in S$ untested.

\step{Availability of trials.}Expose the earlier rounds and put $U=U_{j-1}$ and $s=|U|$. If $s\ge\Lambda/8$ we are done. Otherwise the target for the round is
\[
     M_s=\min\{s d^{1/3},\Lambda/8\}.
\]
The external neighbourhood $B$ of $U$ consists of high vertices since $U$ is a union of blocks. By \eqref{eqB}, $|B|\ge B_0=\alpha s/(3\ln d)$. We shall inspect at most $N=\lfloor B_0/2\rfloor$ vertices of this fixed $B$.

Start with $R=U$. Until $|R|\ge M_s$ or $N$ trials have been made, take the first uninspected vertex of $B$ in a fixed order having at least $C/2$ neighbours outside $R$. Reveal its $P_j$ bit. On success add to $R$ every block it touches. Thus $R\subseteq U_j$ at all times, and each success adds at least $C/2$ new vertices.

To see that a trial is always possible, every ineligible vertex of $B$ has more than $C/2$ neighbours in $R$. Only vertices of $R$ of degree at most $Kd$ can receive these edges. Until the target is reached the number of ineligible vertices is therefore at most
\[
         \frac{2Kd|R|}{C}\le 2Ks d^{-1/6}<B_0/4
\]
for large $d$ depending on $\alpha$. Fewer than $B_0/2$ vertices have already been inspected.

\step{The conditional distribution.}Let $\mathcal F_i$ be generated by the earlier rounds, the first $i$ inspection identities and outcomes, and any padding bits used so far. While trials continue, the next identity is $\mathcal F_i$-measurable. For every possible history the event producing it specifies only the inspected bits of this round. This follows inductively because both eligibility and the update of $R$ are deterministic given the preceding answers and the fixed graph. The uninspected bits still have product law of rate $\theta$, even for a vertex inspected in a previous round.

If the target is reached early, complete the sequence to length $N$ with fresh independent Bernoulli$(\theta)$ bits. Each next bit now has conditional probability $\theta$ of being one for every history. Multiplying conditional probabilities gives a binomial sum $X$ with mean $\mu=N\theta$. On failure to reach the target all $N$ trials were genuine, so
\[
       |U_j|<M_s\ \Longrightarrow\ X<\lceil 2sd^{1/3}/C\rceil .
\]
As $s\ge C$, we have $N\ge B_0/3$ for large $d$, whence
\[
 \mu\ge B_0p/6\ge\frac{\alpha s}{18d},\qquad
 \frac{\lceil 2sd^{1/3}/C\rceil}{s/d}
 \le 2d^{-1/6}+d^{-1/2}\le\alpha/36 .
\]
The conditional failure probability is therefore at most
\[
 \pr(X\le\mu/2)\le 2^{\mu/2}(1-\theta/2)^N
 \le e^{-\mu/8}\le\exp(-\alpha\sqrt d/144).
\]
Here the probabilities refer to the distribution conditional on the earlier rounds. The first estimate uses Markov's inequality for $2^{-X}$, and the last uses $s/d\ge\sqrt d$.

\step{From vertices to components.}Since $Cd^{2/3}>d^2\ge\Lambda$, two successful rounds reach $\Lambda/8$. Averaging the second conditional bound over the first round and adding the first failure probability gives
$\pr(|U_2(v)|<\Lambda/8)\le2\exp(-\alpha\sqrt d/144)$, where we indicate the start $v$ explicitly. Each kept component smaller than $\Lambda/8$ contains at least one inserted $v$ for which this event holds. Consequently, for every outcome,
\[
 Q\le8n/\Lambda+\sum_{v\ \mathrm{high}}\ind_{\{|U_2(v)|<\Lambda/8\}}.
\]
Take expectations and use $\Lambda\le d^2$. Neither conditioning on insertion nor independence across starting vertices is required.
\end{proof}

\subsection{The price of discarding a block}
Write $\mathcal D$ for the collection of discarded blocks. Charging all incident edges of these blocks would ignore the reduction in the number of vertices. Instead measure the change in $e-(\rho-\ell)|V|$.

\begin{lemma}\label{discard}
For a block $U$ put $E(U)=e(H[U])+|\partial U|-(\rho-\ell)|U|$. Then
\[
 E(U)\ge0,\qquad \EE\sum_{U\in\mathcal D} E(U)
      \le n(\ell u+2d^{-\alpha/2}).
\]
\end{lemma}
\begin{proof}
The first inequality follows from \eqref{incident}. There is no edge between distinct blocks and none between high vertices. Thus summing over all blocks counts every edge exactly once. If $h$ vertices are high, then $h\le 2\rho n/C$ and
\[
 \sum_U E(U)=\rho n-(\rho-\ell)(n-h)\le\ell n+2\rho^2 n/C .
\]
Discard requires $|U|<\Lambda/8$ and no neighbour in $S$ outside the block. Every external neighbour is high, so the latter condition implies that the external neighbourhood misses $P$. By \eqref{eqB} each fixed block is discarded with probability at most $u$. Multiply the preceding sum of nonnegative, deterministic quantities by $u$, using $d^2u/C=d^{-\alpha/2}$.
\end{proof}

\subsection{Merging cells and assigning high vertices}
Initially the kept components are the \emph{cells}. A cell consists of whole kept blocks and some high vertices. It has a connected core containing all its vertices of $S$. Every vertex of the cell outside its core and $Z$ has a neighbour in the core. A high vertex outside $S$ is initially \emph{unused}.

A \emph{contact} of an unused $v$ in a cell is a neighbour of $v$ in that cell outside $Z$, possibly already in its core. Write $m_v$ for the number of cells with a contact. All contacts have degree at most $Kd$. We can add any contact to its core while preserving connectivity, since the contact is either already in that core or adjacent to it. This follows from the preceding invariant, which also explains why contacts in $Z$ are excluded.

\begin{lemma}\label{mergers}
The cells can be merged at a total cost in degree sum at most $3\Lambda Q$ so that the remaining unused vertices satisfy
\[
    I:=\sum_{\substack{v\ \mathrm{unused}\\m_v\ge2}}m_v
          \le 4\rho n/d^2 .
\]
\end{lemma}
\begin{proof}
Whenever $m_v\ge2$ and $\dd(v)\le\Lambda(m_v-1)$, replace those $m_v$ cells by their union together with $v$. Join their cores by adding $v$ and one contact per cell. Mark $v$ used and recompute all counts. The cell invariant is preserved. The old cores stay intact, so no path through $Z$ has to be separated or assigned to another cell.

If a high vertex exists then $n>C>Kd$ and $d^2>Kd$, so $\Lambda\ge Kd$. The degree cost is at most
\[
  \Lambda(m_v-1)+Kd\,m_v\le 3\Lambda(m_v-1).
\]
The number of cells decreases by exactly $m_v-1$, proving the cost bound. If $\Lambda=n$ every unused vertex meeting at least two cells qualifies for merging, since $\dd(v)<n$. Otherwise, at termination, $m_v\ge2$ implies
$m_v\le2(m_v-1)<2\dd(v)/d^2$. Sum the degrees to obtain the claim.
\end{proof}

An unused vertex with $m_v=0$ is omitted. Assign every other unused vertex to each cell it touches. These assignments concern only the possible remainders. In particular the vertex itself stays outside all the cores. When $m_v\ge2$ add a contact to the core of each assigned cell if needed. These additions cost at most $Kd\,I$. The total number of copies beyond the first is at most $I$, so the loss due to extra vertices at target density $\rho-\ell$ is at most $\rho I$. Together these charges are bounded by $4(K+1)n$.

The remaining case $m_v=1$ has no duplication cost. It could still cost as much as $Kd$ per vertex to give each such vertex a neighbour in its core. We show that nearly all these neighbours are already present.

\begin{lemma}[Single appearances]\label{single}
For each unused $v$ with $m_v=1$ add a contact to the unique core if it has no neighbour there. If $J$ such additions are made, then
\[
 \EE(Kd\,J)\le 2K\sqrt d\,b_1n=o(n),\qquad
 b_1=d^{-1-\alpha}+\lceil\rho\rceil p(u+z).
\]
\end{lemma}
\begin{proof}
Fix a high vertex $v$ before sampling and choose a fixed set $Y_v$ of $\lceil\rho\rceil$ neighbours. For $y\in Y_v$ let $U_y$ be its block. Define
\[
 D_y=\{|U_y|<\Lambda/8,\ P\text{ misses the external neighbourhood of }U_y\}.
\]
This event contains $\{U_y\in\mathcal D\}$ and has probability at most $u$. It uses only bits outside $U_y$. Likewise $y\in Z$ tests only the external boundary of the fixed component of $H[V(Kd)]$ containing $y$, and has probability at most $z$. In particular the \emph{union} of these tests ignores the bit at $y$. Hence
\[
 \pr\big(\{y\in P\}\cap(D_y\cup\{y\in Z\})\big)
    =p\,\pr(D_y\cup\{y\in Z\})\le p(u+z).
\]
If $y\in P$ and both tests fail, then $y\in S$ lies in a kept block. It remains in its core through every merger. Consequently, if $v$ requires an addition in a unique cell, either $P$ misses $Y_v$ entirely or the joint event in the last display occurs for some $y\in Y_v$. The first event has probability at most $d^{-1-\alpha}$ and the union of the others has probability at most $\lceil\rho\rceil p(u+z)$. This bounds the unconditional probability of an addition for $v$ by $b_1$. The merger history and even the event $m_v=1$ may depend on the bit at $y$. We have conditioned on neither.

There are at most $2\rho n/C$ possible $v$, so $\EE(Kd\,J)\le Kd(2\rho n/C)b_1$. Finally $\lceil\rho\rceil p\le3\ln d$ and $\sqrt d\,u=d^{-\alpha/2}$, giving the stated limit.
\end{proof}

\subsection{The surplus}
Write $S'=S\setminus\bigcup_{U\in\mathcal D}U$. For each final cell $F_i$ with core $X_i$, let $B_i$ be the unused high vertices assigned to it and set
\[
    H_i=H\big[(F_i\setminus(X_i\cup Z))\cup B_i\big].
\]
Each vertex of $H_i$ has a neighbour in $X_i$ by an edge of $H$. This follows from the cell invariant for vertices of $F_i$, and from the contact rule for $B_i$. A candidate may be empty. Only one candidate will be used.

The following deterministic bound allows us to average without any assumptions about correlations between the choices. Define
\begin{equation}\label{costA}
 A=\mu(Z)+2Kd\,c(S)+4\sum_{j<a}r_jq_j+3\Lambda Q+(Kd+\rho)I+Kd\,J .
\end{equation}
\begin{lemma}\label{balance}
For every outcome, writing $\lambda=\rho-\ell$,
\begin{align}
 \sum_i\big(e(H_i)-\lambda|V(H_i)|\big)
 &\ge \ell n-\sum_{U\in\mathcal D} E(U)
 -\sum_{v\in S'}(\dd(v)-\lambda)-A .\label{surp}
\end{align}
\end{lemma}
\begin{proof}
First delete the discarded blocks. The number of edges removed is exactly
$\sum_{U\in\mathcal D}(E(U)+\lambda|U|)$ since no edge joins distinct blocks. Next remove all of $S'$ and all remaining vertices of $Z$ and the cores. The edges lost in this second operation number at most
\[
     \sum_{v\in S'}\dd(v)+A-\rho I .
\]
Indeed the first term of \eqref{costA} pays for all of $Z$, including any shortcut paths. The next two terms pay for every other initial core vertex outside $S$ by Lemma~\ref{join}. The merger and contact terms pay for every subsequent addition. We have excluded the allowance $\rho I$ for extra order.

Every edge still present appears in some candidate. If both ends have degree at most $C$, they lie in one kept block. Otherwise exactly one endpoint is high, since high vertices are independent. That endpoint must be unused, and the other is a contact outside $Z$ in a kept cell. The assignment rule includes the high endpoint in the corresponding candidate. This also shows that every omitted unused vertex is now isolated.

Finally,
\[
 \sum_i |V(H_i)|\le n-\sum_{U\in\mathcal D}|U|-|S'|+I ,
\]
since only unused high vertices can occur more than once. Subtract $\lambda$ times this estimate from the edge lower bound, using $e(H)=\rho n$ and $\lambda I\le\rho I$. This gives \eqref{surp}, including the case of no cells.
\end{proof}

\begin{table}[htbp]\centering\small
\caption{Expected costs per vertex in \eqref{surp}. The first six rows bound $\EE A/n$. The two rounds estimate $Q$ using the original sample. The main cost $p\rho$ of that sample is separated from the last row.}\label{costs}
\begin{tabular}{@{}lll@{}}\toprule
Charge & Bound after division by $n$ & Reason\\\midrule
$\mu(Z)$ & $2dz$ & Lemma~\ref{alter}\\
$2Kd\,c(S)$ & $4K/\alpha$ & Lemma~\ref{alter}\\
$4\sum_{j<a}r_jq_j$ & $72+32\alpha^{-2}d^{-\alpha/2}$ & Lemma~\ref{unmarked}\\
$3\Lambda Q$ & $27$ & Lemma~\ref{grow}\\
$(Kd+\rho)I$ & $4(K+1)$ & Lemma~\ref{mergers}\\
$Kd\,J$ & $2K\sqrt d\,b_1$ & Lemma~\ref{single}\\\midrule
Discarded excess & $\ell u+2d^{-\alpha/2}$ & Lemma~\ref{discard}\\
Alteration beyond $P$ & $2db_0$ & Lemma~\ref{alter}\\
Sample beyond $p\rho n$ & $p\ell$ & \eqref{samplecost}\\\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Completion of Proposition~\ref{extract}]
The saving from deleting a sampled vertex is essential here. Each $\dd(v)-\lambda$ is nonnegative by \eqref{incident} and at most $\dd(v)$. Since $S'\subseteq P\cup(S\setminus P)$,
\begin{equation}\label{samplecost}
 \EE\sum_{v\in S'}(\dd(v)-\lambda)
 \le p(2\rho n-\lambda n)+\EE\mu(S\setminus P)
 \le p(\rho+\ell)n+2dnb_0 .
\end{equation}
This calculation uses only the marginal inclusion probabilities of $P$. In particular the main cost is $p\rho n$, half its expected degree sum.

In Table~\ref{costs} the terms tending to zero sum to at most one for all sufficiently large $d$ depending only on $\alpha$. Indeed $p\ell=O_\alpha((\ln d)^2/d)$ by \eqref{rholower}, and all the other vanishing terms are $O_\alpha((1+\ln d)d^{-\alpha/2})$. Since $\ell-p\rho=\alpha\ln d$, the expected left side of \eqref{surp} is at least
\[
 n\big(\alpha\ln d-4K/\alpha-4K-104\big)>0
\]
once, in addition, $d>\exp((4K/\alpha+4K+104)/\alpha)$. Here $104=72+27+4+1$.
Some outcome has strictly positive total surplus, so one $H_i$ is nonempty with density above $\lambda$. Take $X=X_i$ and $G'=H_i$. The score comparison following \eqref{rholower} finishes the proof.
\end{proof}

\subsection{Iteration from a densest subgraph}
\begin{proof}[Proof of Theorem~\ref{main}]
Start with a subgraph of maximum density $d$, of order $N$. At most $2N/K$ vertices have degree above $Kd$. Delete the edges between these vertices. Their induced density was at most $d$, so at most $2dN/K$ edges are lost. The resulting graph has independent vertices of degree above $Kd$ and score at least
\[
 \frac{(1-2/K)d}{1+\alpha}\ge(1-2\alpha)d .
\]
To obtain $m_0=\lfloor(1-12\alpha)d/\ln d\rfloor$ branches the initial reserve \eqref{reserve} suffices, since
$6\alpha+(1+4\alpha)(1-12\alpha)=1-2\alpha-48\alpha^2$.

Apply Proposition~\ref{extract} as long as at least two branches are needed. In the second outcome retain the core and continue inside the single chosen candidate, decreasing $m$ by one. The high-degree independence condition is hereditary because degrees can only decrease. Each earlier core is disjoint from the entire current graph and dominates it, so a model found there completes the required sequence. If $m$ reaches one, take any remaining vertex. For every fixed $\alpha$ in the stated range this gives $m_0$ branches once $d$ is sufficiently large. Letting $\alpha$ decrease to zero proves the density assertion.

For any fixed $c>0$, average degree at least $2(1+c)t\ln t$ implies $d\ge(1+c)t\ln t$. Since $x/\ln x$ is eventually increasing and $\ln((1+c)t\ln t)\sim\ln t$, this forces at least $t$ branches for large $t$. Proposition~\ref{bip} with arbitrarily small fixed $\varepsilon$ gives the matching lower bound.
\end{proof}

\section{A deterministic algorithm for prescribed demands}\label{algorithm}
The sharp argument uses arbitrary sets in \eqref{eqA} and a two-round exploration whose expected cost is difficult to compute exactly. Here we replace the order-dependent weight by a penalty on maximum degree. This costs a factor of two in the starting score, but now only components at specified degree levels need to be tested. All notation for the extraction is local to this section.

\subsection{A computable score}
Write $\rho(H)=e(H)/|V(H)|$ for a nonempty graph, with $e(H)$ its edge count.
Fix a scale $d$ and assume
that all subgraphs have density at most $2d$. Throughout the extraction let
\[
 b=\lceil\log_2 d\rceil\ge64,\quad f=\lceil b^{1/3}\rceil,\quad
 r_j=df\,2^j\ (0\le j\le b),\quad L=1+b\sum_{i=1}^b\frac1{i2^i}.
\]
Here $b\ln2\le L\le b\ln2+1$ by summing the series for $\ln2$ and bounding
the tail. This rational choice simplifies computation.
Assume the vertices of degree greater than $r_0$ form an independent set.
The preprocessing below enforces this once, at a cost $O(d/f)$ in density.

For a nonempty graph $H$ let $J(H)$ be the least $j$ with $\Delta(H)\le r_j$,
using $b$ if necessary. Define
\[
       w_j=1+j/b,\qquad \Phi(H)=\rho(H)/w_{J(H)} .
\]
A sample taken at rate about $L/\Phi$ reduces density by about $w_J L$.
Dividing by $w_J$ keeps the loss of score close to $L$ even at the top level.
The same factor controls how many components will need expensive connections.

For an integer $k\ge1$ put
\[
       c_k=L+2\lceil\sqrt{kL}\rceil+2k,\qquad
       B_k=c_k+200(f^2+k).
\]
\begin{lemma}\label{one}
Under the scale and independence hypotheses above, if $\Phi(G)\ge\max\{d/f,2B_k\}$, there exist a nonempty connected set $X$
and a nonempty induced subgraph $G'$ outside $X$ with
\[
   \Phi(G')\ge\Phi(G)-B_k,\qquad |N_G(v)\cap X|\ge k\quad(v\in G').
\]
\end{lemma}
\begin{proof}Choose a nonempty induced subgraph $H$ of $G$ maximizing $\Phi$.
Put $n=|V(H)|$, $J=J(H)$, $M=r_J$, $F=\Phi(H)$ and $\rho=w_J F$.
Deleting a vertex of degree below $\rho$ would improve the score, so
$\delta(H)\ge\rho$. For nonempty $U$ of size $s$ and $i=J(H[U])$, its edge
boundary satisfies
\begin{equation}\label{eq3}
        |\partial U|\ge s(\rho-\rho(H[U]))\ge s F(J-i)/b .
\end{equation}
Indeed the complement spans at most $\rho(n-s)$ edges by maximality and
monotonicity of the level. Subtract the edges on each side and compare the score
of $H[U]$. Each outside vertex contributes at most $s$ boundary edges.
\step{Sampling.}
All degrees hereafter in Lemma~\ref{one} are measured in $H$. Sample vertices independently
at rate $p=c_k/F\le1/2$ to obtain $P$. Adjoin all vertices with fewer than $k$
neighbours in $P$ to form $S$. For the number $Z$ of sampled neighbours of a
vertex, $\mu=\EE Z\ge c_k$. Applying Markov's inequality to $(k/\mu)^Z$ gives
\begin{equation}\label{eq4}
 \pr(Z<k)\le e^{-\mu+k+k\ln(\mu/k)}\le e^{-L}\le 2^{-b}.
\end{equation}
In detail, $\EE z^Z\le\exp(\mu(z-1))$ for $z=k/\mu<1$, and $Z<k$ implies $z^Z\ge z^k$. The exponent in \eqref{eq4} decreases for $\mu\ge k$. Substitute the lower bound $\mu\ge L+2\sqrt{kL}+2k$ and put $x=\sqrt{L/k}$. Then
$\ln(1+(1+x)^2)\le\ln 2+2\ln(1+x)\le1+2x$, giving the exponent at most $-L$.

\step{Initial cost.}Write $Z_v=|N(v)\cap P|$. The number of components of
$H[S]$ is bounded by
\[
 Q_-=\sum_{v\in P}\frac1{1+Z_v}+\sum_{v}\ind_{\{Z_v<k\}},\qquad
 \EE Q_-\le n/\rho+n2^{-b}.
\]
Each component of $H[P]$ contributes at least one to the first sum. For a vertex
of degree $a$, its expected contribution is
$p\int_0^1(1-p+px)^a\,dx\le1/(a+1)$, by expanding the binomial.

\step{Components with no high sampled or added vertex.}Let $V_j$ comprise the
vertices of degree at most $r_j$. Every component of $H[S\cup V_j]$ contains
a vertex of $S$. A component avoiding $S\setminus V_j$ is a whole component
$U$ of $H[V_j]$ whose external neighbourhood $N_U$ misses $P$. Write $Y_j$
for the number of components of $H[V_j]$ with this last property. We claim
\begin{equation}\label{eq5}
                             \EE Y_j\le 5 f^2 n/M .
\end{equation}
For $s=|U|\ge\rho/2$, divide \eqref{eq3} by $s$ to get $|N_U|\ge F(J-i)/b$ where $i=J(H[U])$.
Thus the miss probability is at most $2^{i-J}=r_i/M\le2f^2s/M$.
Indeed $r_0=df\le f^2\rho$, and $r_i<2s$ for $i>0$.

For $s<\rho/2$ the minimum degree gives $|N_U|\ge\rho-s$. Using
$\lambda=b\ln2/F\le p$ gives
\[
  e^{-p|N_U|}\le 2^{-b-J}e^{\lambda s}
   \le 2^{-b-J}\big(1+2s\,2^b/\rho\big)\le 5 f^2s/M.
\]
The middle bound is the chord of the exponential on $[0,\rho/2]$, since
$e^{\lambda\rho/2}=2^{(b+J)/2}\le 2^b$. For the last bound, multiply by $M=df\,2^J$ and use
\[
 df\,2^{-b}+2df s/\rho\le f+2f^2s\le 5f^2s .
\]
Summing over the fixed components of $H[V_j]$ proves \eqref{eq5}.

Let $A_j$ be the number of components of $H[S\cup V_j]$ meeting
$S\setminus V_j$. Fix one total order breaking ties in degree. In each such
component mark its highest ranked vertex above $r_j$, which belongs to $S$.
All neighbours of a marked vertex lie in $W=V_0$ by independence above $r_0$.

\step{Disjointness across levels.}Distinct marked vertices, even at different
levels, have disjoint neighbourhoods. If two shared a neighbour in $W$, then at
the level where the lower ranked vertex was marked the higher ranked vertex
would also be present, in the same component and above the same threshold.
This contradicts the marking rule. Summing a geometric series for each vertex
ever marked gives
\begin{equation}\label{eq6}
       \sum_{j=0}^J r_j A_j
       \le 2\sum_{v\ \mathrm{ever\ marked}}\dd(v)\le 2n.
\end{equation}

\step{Connecting the sample.}Start with $S$ chosen. At levels $j=0,\ldots,J$,
join the chosen vertices within each component of $H[S\cup V_j]$. A merger takes
at most two additional vertices in $V_j$. Indeed, minimize path length between
distinct chosen components in this region. If the length were at least four, the
vertex two steps from the start would be unchosen and adjacent to $S$. A neighbour
in the starting component shortens the path to the end. Any other such neighbour
gives a path of length three from the start to another component.

Write $q_j$ for the number of components of $H[S\cup V_j]$. The degree sum
of additions is at most $2r_0 Q_-+4\sum_{j<J}r_j q_j$. Each final component,
called a cell, has a connected chosen core. Every unchosen vertex in a cell
has at least $k$ neighbours in its core. Indeed, it was outside $S$ and thus had $k$ neighbours in $P\subseteq S$ in its own component at the final level. These neighbours stay in the core as cells merge.

\step{Above the cap.}Let $B=V(H)\setminus(S\cup V_J)$. If nonempty then
$M=df\,2^b$. All neighbours of $B$ lie in $W$. For unused $v\in B$ write $m_v$
for the number of cells it touches. When $m_v\ge2$ and
$\dd(v)\le M(m_v-1)$, merge these cells, adding $v$ and one neighbour in each
to the combined core. These neighbours lie in or next to their cores. The cost
is at most $3M(m_v-1)$ since $m_v\le2(m_v-1)$. Recompute the counts and repeat.

These mergers cost at most $3M q_J$ by telescoping. Since $q_j\le A_j+Y_j$,
\eqref{eq6} bounds the degree sum of all additions since choosing $S$ by
\begin{equation}\label{eq7}
                Z_*=2r_0 Q_-+8n+4\sum_{j=0}^{J}r_j Y_j.
\end{equation}
Since $\sum_{j\le J}r_j<2M$, \eqref{eq5} and \eqref{eq7} give
\[
                \EE Z_*\le 4 f^2 n+8n+40f^2 n\le 52 f^2n .
\]
At termination an unused $v\in B$ with $m_v\ge2$ satisfies $m_v\le2(m_v-1)<2\dd(v)/M$ by the stopping rule. The bound $m_v\le2\dd(v)/M$ also holds for $m_v\le1$, since now $\dd(v)>M$. Thus the total number $I$ of incidences of unused
vertices with cells satisfies
\begin{equation}\label{eq8}
               I\le 4\rho n/M\le 8n/(df)
\end{equation}
when $B\ne\varnothing$, and otherwise $I=0$.

In each cell where an unused $v$ has at least $k$ neighbours, add $k$ such neighbours
to the core and include $v$ in that cell's candidate remainder. These additions
preserve connectivity and cost at most $kdf I$. Also include in the candidate
all vertices of the cell outside the enlarged core. Thus the candidate is disjoint
from its core and every vertex of it sees the core at least $k$ times.

\step{Edge accounting.}Write $H_i$ for the induced candidate graphs. They
have total order at most $n-|S|+I$. Their total number of edges is at least
\begin{equation}\label{eq9}
       \rho n-\sum_{v\in S}\dd(v)-Z_* -kdf I-kI.
\end{equation}
Indeed, edges inside the original regions survive unless an endpoint was chosen.
An unused vertex has neighbours only in those regions. A qualifying incidence
keeps all remaining edges in that cell, and a nonqualifying incidence costs
fewer than $k$. Only unused vertices can occur repeatedly.

Put $\ell=w_J B_k\le \rho/2$. To achieve density at least $\rho-\ell$, by \eqref{eq8}--\eqref{eq9}
it suffices to place the following quantity strictly below $\ell n$.
\begin{equation}\label{eq10}
  Z_*+\sum_{v\in S}(\dd(v)-\rho+\ell)+(16k+16)n .
\end{equation}
Here $(kdf+k+\rho)I\le 8n(k+k/(df)+2/f)\le (16k+16)n$ using $\rho\le2d$. All summands indexed by $S$
are nonnegative. By \eqref{eq4} their sum has expectation at most
$p(\rho+\ell)n+4n$, since $\sum_v\dd(v)\le4dn$.

The main term is $p\rho=w_Jc_k$. For the correction $p\ell=w_Jc_kB_k/F$, if $k>L$ then $F\ge2B_k$ and $w_J\le2$ give $p\ell\le c_k\le6k$. Otherwise $c_k\le6L$ and $f^2\le L$, so $B_k\le406L$ and
\[
 p\ell\le 4872 L^2 f/d\le 4872 b^3/2^{b-1}\le1 .
\]
Indeed for $b\ge64$, $f\le(5/4)b^{1/3}$ gives $f^2\le b\ln 2\le L\le b$, and $b^3/2^{b-1}$ decreases. Hence the expectation in \eqref{eq10}
is at most $(w_Jc_k+52f^2+22k+21)n<\ell n$. For each outcome the sum of $e(H_i)-(\rho-\ell)|V(H_i)|$ over candidates is at least $\ell n$ minus \eqref{eq10}. Hence some outcome has a strictly positive sum and at least one nonempty candidate has density above $\rho-\ell$. Its level cannot increase,
so its score is at least $F-B_k$. Only that candidate is used. \end{proof}

\subsection{Iteration}
Let $G_0$ be the input graph. Return the empty ordering for empty input.
Remove minimum-degree vertices successively. The largest removal degree is
$\kappa=\kappa(G_0)$, since any subgraph has minimum degree at most the removal
degree of its first vertex. Put
\[
        d=\max\{\rho(G_0),\kappa/2\}.
\]
Every subgraph has density at most $\kappa\le 2d$ by counting edges forward.
Either the input or the stage attaining $\kappa$ has density at least $d$.
For $d\le 2^{63}$ return the order. The two degree parameters are then absolutely bounded, a case covered by the error term in \eqref{eq2}. Otherwise use the parameters above.

\step{Preprocessing.}In the selected graph on $n$ vertices at most $4n/f$
vertices have degree above $df$. Remove all edges between these vertices.
Their induced density was at most $2d$. Writing $j_0$ for the level after this
deletion, the score is at least $d(1-8/f)/w_{j_0}$. Vertices above $df$ remain
independent in all subsequent subgraphs. Test whether
\begin{equation}\label{eq11}
 \frac{d}{w_{j_0}}(1-8/f)\ \ge\ d/f+\sum_{i<t}B_{k_i}+2\max_{i<t} B_{k_i}.
\end{equation}
If so, apply Lemma~\ref{one} for $k_1,\ldots,k_{t-1}$, each time retaining only the
selected candidate. The test leaves the required reserve at every step.
The successive cores followed by any surviving vertex satisfy \eqref{eq1}, by nesting.

\step{When the test fails.}Return the removal order. Both degree parameters
are at most $2d$. We verify \eqref{eq2}. Since $f=\Theta((\ln d)^{1/3})$ and
$L=\ln d+O(1)$, we have
\[
 \begin{aligned}
 \sum_{i<t} B_{k_i}
   &\le (t-1)L+2\sqrt{(t-1)RL}+O(tf^2+R),\\
 \max_{i<t}B_{k_i}&=O(L+R).
 \end{aligned}
\]
The first line uses Cauchy--Schwarz on $\sum\sqrt{k_i}$, and the second uses $2\sqrt{k_i L}\le k_i+L$. Multiplying the failed test \eqref{eq11} by $w_{j_0}\le2$ gives
\[
 d\le 2t\ln d+
 O\!\left(d/f+t(\ln d)^{2/3}+\sqrt{tR\ln d}+R+\ln d\right).
\]
First absorb $d/f$ for large $d$ and use $2\sqrt{xy}\le x+y$ to get
$d=O(t\ln d+R)$. Hence $d=O(t\ln t+R)$, since if $d$ exceeds twice the
implicit multiple of $R$ then $d/\ln d=O(t)$ and $x/\ln x$ increases for $x>e$.

Now $t\ln d\le t\ln t+O(t\ln(2+\ln t)+R)$ by $\ln(1+R/t)\le R/t$.
Also $d/f=O(t(\ln t)^{2/3}+R)$ by monotonicity of $x/(\ln x)^{1/3}$ for
large $x$. Substitution gives \eqref{eq2} for $2d$, with bounded cases absorbed by the
absolute constants. In particular the substitution under the square root is valid because
$tR\ln d=O(tR\ln t+R^2)$.
\subsection{Local comparisons and conditional expectations}
We describe how to implement every step, using the method of conditional expectations~\cite{rag}.
\step{Local search.}In each use of Lemma~\ref{one} start with $H=G$. Compare its
score with the scores of the following nonempty induced subgraphs.
\begin{itemize}\setlength\itemsep{1pt}
 \item Delete each single vertex in turn, testing the resulting graph.
 \item For each $j\le J(H)$ and each component $U$ of $H[V_j]$, test
 both $H[U]$ and $H-U$ when nonempty.
\end{itemize}
On a strict improvement replace $H$ with that subgraph and restart, recomputing
all degrees and levels. There are fewer than $|V(G)|$ replacements. At termination,
the score has not decreased and all comparisons actually used for minimum degree
and \eqref{eq3} hold. In particular the sets tested for \eqref{eq3} are fixed components, even though the regions later merged depend on the sample. This is the only role of global maximisation.

\step{Computing \eqref{eq10}.}After this search the sets $V_j$ and $N_U$ are fixed.
Reveal the bits of $P$ one at a time, each time choosing a value for which the
conditional expectation of \eqref{eq10} does not increase. The old expectation is a
weighted average of the two new ones. Here are all the required calculations.

For a vertex $v$ let $h$ be the number of its neighbours already selected in $P$
and $u$ the number undecided. Write $a_v$ for its own conditional probability of
selection, in $\{0,p,1\}$. The conditional law of $Z_v$ has masses
\[
                  \pi_i=\binom ui p^i(1-p)^{u-i}
           \quad\text{at }h+i,\qquad 0\le i\le u .
\]
Put $z=\sum_{h+i<k}\pi_i$. The conditional probability of membership in $S$
is $a_v+(1-a_v)z$. The contribution to $\EE Q_-$ is
$a_v\sum_i\pi_i/(1+h+i)+z$, by independence of the vertex's own bit.
For a fixed $N_U$ the miss probability is zero if it already contains a selected
vertex, and $(1-p)^u$ if $u$ of its members are undecided and none selected.
Linearity now gives \eqref{eq10} without simulating any adaptive mergers.

\step{Bit complexity.}All level choices and rounded roots use integer comparisons.
$L$ has a denominator dividing $2^b b!$, and $b=O(\log |V(G_0)|)$.
If $p$ has denominator $Q$ and $N=|V(G_0)|$, the probabilities above have
common denominator dividing $Q^N$, with an additional factor $(N+1)!$ sufficient
for the reciprocals in $Q_-$. These have polynomial bit length. The remaining
rational coefficients do as well, including for binary input demands.
After fixing the sample, ordinary graph searches implement the mergers and
find the best nonempty candidate. This proves Theorem~\ref{alg}.

\section{Colouring and recolouring}\label{colour}
Illingworth and Steiner~\cite{is} disproved the conjecture $\chi(G)\le\hd(G)$. For ordinary clique minors Norin and Steiner~\cite{ns} obtained a linear bound, subsequently improved by Norin~\cite{nor} to $3h(G)-2$ for nonempty graphs with Hadwiger number $h(G)$. An ordinary branch set enlarged along a path retains its contacts. In a dominating model each new vertex would also have to see every earlier branch.

\begin{theorem}
If $G$ has no dominating $K_t$-model, then it is $(2+o(1))t\ln t$-degenerate
and colourable with $(2+o(1))t\ln t$ colours, including list and correspondence
(DP) colouring. With $D=\kappa(G)+1$, any two legal correspondence colourings from
fixed lists of size $3D$ are joined by at most $2|V(G)|$ legal changes of one vertex.
\end{theorem}
\begin{proof}Repeatedly remove a minimum-degree vertex and colour in reverse order.
Each edge forbids a matching of pairs of colours from its endpoint lists, so a
coloured neighbour rules out at most one choice. Lists of size $D$ suffice.
Apply Theorem~\ref{main} to every nonempty subgraph, since exclusion is hereditary and minimum degree is at most average degree.

For the last assertion, choose temporary colours in reverse order, avoiding
conflicts with the initial, temporary and final colours of every later neighbour.
There are at most $3(D-1)$ exclusions. Switch to temporary colours in forward
order and to final colours in reverse order. On each edge, the earlier vertex
holds its temporary colour throughout the later vertex's changes. \end{proof}
Here correspondence colouring is in the sense of Dvo\v r\'ak and Postle~\cite{dp}. List colouring is the case in which equal colours conflict.

\subsection{Linear bounds in locally sparse graphs}
\begin{theorem}\label{lists}
Fix $0<\eta<1$. Suppose $\hd(G)<t$, $|V(G)|\le\exp(t^{1-\eta})$ and each
subset of at most $\lceil 5t\ln t\rceil$ vertices in any one neighbourhood spans at most
$t^{2-\eta}$ edges. Then $\chi(G)\le\chi_\ell(G)=O_\eta(t)$.
For the fractional chromatic number the same linear bound holds without the
order condition. Triangle-free graphs satisfy the local condition automatically.
\end{theorem}
The ordinary colouring conclusion follows from Brada\v c et al.~\cite[Theorem~1.2]{bra} and Theorem~\ref{alg}. Indeed take degeneracy parameter $D=\lceil5t\ln t\rceil$ and sparsity parameter $t^\eta$ in their theorem. Both logarithms in its denominator are $\Omega_\eta(\ln t)$. The fractional conclusion also follows from the stronger fractional DP-colouring theorem of Dhawan, Nguyen and Rathi~\cite{dnr} with the same parameters. We include it because it falls directly out of the independent-set estimate needed for arbitrary lists. The random independent set below uses Martinsson's update rule~\cite{mar} with the cap of Brada\v c et al.~\cite{bra}. For lists the extra step is to control the number of neighbours left uncoloured after a phase, even when the eligible vertices vary with the colour.

\begin{proof}
\step{Setup.}It suffices to take $t$ large. Set $D=\lceil 5t\ln t\rceil$.
By Theorem~\ref{alg} we can order the vertices with at most $D$ earlier neighbours
each. Write $N^-(v)$ for those neighbours. Work in any induced subgraph with
at most $r$ earlier neighbours per vertex, where $D^{1-\eta/4}\le r\le D$.
Put $\gamma=\eta/32$, $a=\gamma\ln D/r$ and $A=aD^{3\gamma}=o(1)$.

\step{One independent set.}Initialize all weights to $a$. Process vertices
in order. Let $z$ be the current weight, reset to zero if it exceeds $A$.
Select the vertex with probability $1-e^{-z}$. On selection, set every later
neighbour's weight to zero. Otherwise multiply each such weight by $e^z$.
Selected vertices form an independent set, and conditional selection
probabilities are at most $A$.

The multiplier $e^z$ is the reciprocal of the probability that a neighbour declines selection. This explains both the choice of the update and the following change of measure. To bound the marginal at $v$, run a modified process forcing each vertex of
$U=N^-(v)$ to decline selection, still performing its multiplication. Write
$Z=\sum_{u\in U} z_u$ in this process. Relative to this law the probability
of any history up to $v$ with no selection in $U$ is multiplied by $e^{-Z}$.
This follows by multiplying the transition probabilities. On $Z\le3a r$,
the weight at $v$ is $ae^Z\le A$, so the ordinary probability of selecting it is
at least
\[
 \EE_{\rm forced}\!\left[\ind_{\{Z\le3ar\}}e^{-Z}(1-e^{-ae^Z})\right]
 \ge (a/2)\pr_{\rm forced}(Z\le3ar),
\]
using $1-e^{-x}\ge x/2$ for $0\le x\le1$.

An unforced update preserves each later weight in conditional expectation.
A forced update multiplies it by at most $e^A$. Thus
$\EE_{\rm forced} z_u\le\min\{A,a\exp(A\dd_{G[U]}(u))\}$.
There are at most $2D^{1-\eta/2}$ vertices of degree above $D^{1-\eta/2}$
in $G[U]$, since $e(G[U])\le D^{2-\eta}$. Their total contribution to
$\EE_{\rm forced}Z$ is at most $2AD^{1-\eta/2}=o(ar)$. For the rest,
$AD^{1-\eta/2}=O_\eta((\ln D)D^{-5\eta/32})=o(1)$, so each contributes at most $(1+o(1))a$. Thus $\EE_{\rm forced}Z\le(1+o(1))ar$.
Markov's inequality gives marginal probability at least $a/4$. With $r=D$,
weighting each independent set by $4/a$ times its probability covers every
vertex with weight at least one at total cost $O_\eta(t)$, proving the fractional bound.

\step{One phase.}Suppose every uncoloured vertex has at least
$K=\lceil32/a\rceil$ colours reserved for this phase. Process the distinct colours
one by one. For each colour, run the independent-set process on the remaining
vertices listing that colour and assign it to the selected vertices.

Fix any set $U$ of at most $r$ vertices, for instance the uncoloured earlier
neighbours of a vertex at the start of this phase. Condition on the history up to the start of the current colour. Let $m$ of them
be eligible for the current colour and $X$ receive it. Then
\[
   \EE X\ge am/4,\qquad \EE X^2\le(1+2rA)\EE X .
\]
Both expectations are conditional on this history. For the second bound order the eligible members and let $I_i$ be their selection indicators. If $i<j$, then $I_i$ is known just before the trial at $j$ and the latter has conditional success probability at most $A$. Consequently $\EE(I_i I_j)\le A\EE I_i$. Sum over the at most $r$ possible later indices for each $i$ and use $X^2=X+2\sum_{i<j} I_i I_j$. Write $H=1+2rA$. Since
$e^{-x}\le1-x+x^2/2$ for $x\ge0$, it follows that
$\EE e^{-X/H}\le \exp(-am/(8H))$.

Fix the order of all colours reserved for this phase in advance. Denote the successive values by $m_i,X_i$ and the history just before colour $i$ by $\mathcal H_{i-1}$. Although the eligibility sets change, $m_i$ is $\mathcal H_{i-1}$-measurable. Thus
\[
 \EE\!\left[\exp\big((am_i/8-X_i)/H\big)\mid\mathcal H_{i-1}\right]\le1,\qquad
 \EE\exp\left(\sum_i(am_i/8-X_i)/H\right)\le1
\]
by iteration. If more than $r/2$ of
$U$ remain uncoloured then $\sum_i m_i\ge Kr/2$ since every survivor was eligible at each of its reserved colours, while $\sum_i X_i\le r$ since a vertex receives at most one colour. As $aK\ge32$, the exponent is at least $r/H$. The failure probability is at most $e^{-r/H}$. Now
\[
  r/H\ge \frac{D^{1-\eta/4}}{1+2\gamma(\ln D)D^{3\gamma}}
       =\Omega_\eta\big(D^{1-11\eta/32}/\ln D\big).
\]
This dominates $\ln |V(G)|\le t^{1-\eta}$. We use a union bound only over the earlier-neighbour sets fixed at the beginning of the phase, one per vertex. With positive probability every remaining vertex has at most $r/2$ earlier uncoloured neighbours.

\step{Allocating lists.}Use phases $r=D,D/2,\dots$ while $r\ge D^{1-\eta/4}$,
then finish greedily with $\lceil D^{1-\eta/4}\rceil+1$ fresh colours per list.
The sum $Q$ of the per-list quotas is $O_\eta(D/\ln D)$. Start with $2Q$ colours
per list. Assign each distinct colour independently to one phase or the finish,
with probability its quota divided by $Q$. The binomial bound \eqref{twosided} and a union bound over lists and phases ensure all quotas simultaneously,
since the smallest quota is $\Omega_\eta(D^{1-\eta/4}/\ln D)$ and there are $O(\ln D)$ phases. Each list is a set of distinct colours, giving a binomial count of mean twice its quota. Different lists need not be independent. Fix such an allocation, then choose a successful outcome of each phase in turn. Phases use disjoint colours. This proves Theorem~\ref{lists}. \end{proof}

\section{Restrictions on the model}\label{obst}
\begin{remark}[Parity]
For every $t\ge3$ there is no finite average-degree threshold forcing an
odd dominating $K_t$-model. For $t\ge4$ this holds even among connected
nonbipartite graphs.
In the definition of~\cite{kwy}, branch trees are properly two-coloured
and each pair admits a monochromatic crossing edge. A graph bipartition on
each connected tree agrees with its tree colouring up to one flip. A monochromatic
crossing edge forces the two flips to differ. Three pairwise different binary
flips are impossible. Thus $K_{N,N}$ already rules out any threshold in general.

An odd cycle yields an odd dominating triple by using two consecutive singleton
vertices last and the remaining path first. The path has even length, so its two ends receive the same colour in a proper two-colouring. Give both singletons that colour. For $t\ge4$, attach a triangle to $K_{N,N}$ at
one vertex. Deleting this vertex leaves bipartite components. At most one branch
uses it, leaving an impossible odd triple.
\end{remark}
A different obstruction concerns the order of the first branch. A high-girth graph forces a large final triple. If every small set spans only slightly more edges than a tree, each preceding branch must then be much larger than its suffix.
Call the union of the last several branch sets a \emph{suffix}. We will use the following count here and again in Section~\ref{up}.
\begin{lemma}\label{suffix}
If a suffix of order $s$ has at least two branches and deleting its first branch leaves $s'$ vertices, then the suffix spans at least $s+s'-2$ edges.
\end{lemma}
\begin{proof}
The first branch and the remaining union are connected, the latter because every two branches are adjacent. Their spanning trees contribute $s-s'-1$ and $s'-1$ edges. Each remaining vertex has an edge to the first branch, giving $s'$ more distinct edges.
\end{proof}
\begin{proposition}\label{girth}
Fix $t\ge4$ and any constant $D$. There are graphs of unbounded order $n$
and minimum degree at least $D$ that contain a dominating $K_t$-model and
in which \emph{every} such model satisfies $|T_1|=\Omega_{D,t}((\ln n)^{t-2})$.
\end{proposition}
\begin{proof}Choose $c$ fixed so large that $c/4$ exceeds $D$ and the forcing
bound of Theorem~\ref{alg}. In $G(N,c/N)$ put $g=\lfloor\ln N/(3\ln c)\rfloor$.
With probability tending to one the edge count is $(c/2+o(1))N$ by its variance,
and $\Delta\le\lceil\ln N\rceil$ by the union bound
$N(ec/r)^r=o(1)$ for $r=\lceil\ln N\rceil$. The expected number of cycles
of length at most $g$ is at most $\sum_{i=3}^g c^i=O_c(N^{1/3})$.

Also, for $K=10(2+\ln c)$, every set of order $g\le s\le\sqrt N$ spans at most
$(1+K/\ln N)s$ edges with high probability. Choose the set and its required
edges, rounding edge counts up. The failure probability is at most
\[
      \sum_{g\le s\le\sqrt N}
           (eN/s)^s(ec s/N)^{(1+K/\ln N)s}
        \le\sum_{s\ge g} e^{-2s}=o(1).
\]
Choose an outcome with these properties and at most $N^{2/3}$ short cycles.
Delete one edge per short cycle and repeatedly remove vertices of degree below
$c/4$. The edge budget leaves a nonempty graph of order $n\le N$ tending to
infinity. Indeed edge deletions cost at most $N^{2/3}$ edges, and pruning costs at most $cN/4$, leaving a positive linear number of edges. Taking $c>8$ ensures that the survivors contain a cycle, whose length exceeds $g$.

Let $s_i$ be the order of the union of branches $i$ through $t$. The last three
branches contain a cycle, so $s_{t-2}\ge g$. If $s_1>\sqrt N$ then
$|T_1|\ge s_1/(1+\Delta)$ suffices. Otherwise Lemma~\ref{suffix} and the bound on the number of edges give
$s_i+s_{i+1}-2\le(1+K/\ln N)s_i$ for $i\le t-3$.
As $s_{i+1}\ge g\ge4$, we have $s_{i+1}-2\ge s_{i+1}/2$, whence $s_i\ge s_{i+1}\ln N/(2K)$. The $t-3$ steps give
$s_1\ge g(\ln N/(2K))^{t-3}$ and $s_2=o(s_1)$. Thus $|T_1|=s_1-s_2$ has the claimed lower bound since $n\le N$. \end{proof}

\section{Dominating clique models in random graphs}\label{up}
In Proposition~\ref{girth} we used the scarcity of edges in small sets to force the first branch to be large. We now turn the same count around. Given a bound on the number of vertices, how many branches can the model have before its suffix runs out of vertices?

Throughout Sections~\ref{up}--\ref{chrom} we use the notation of Theorem~\ref{typical}, so $d=np$, $q=-\ln(1-p)$, $P=nq/\ln d$ and $T=\ln n/\ln\ln n$.
Since $q\ge p$, we have $P\ge d/\ln d\to\infty$. Also $P=o(d)$, by $q\le2p$ for $p\le1/2$ and $q=o(\ln d)$ otherwise. The following regimes illustrate the two transitions.
\[
\begin{array}{c|c}
\text{mean degree parameter} & \text{typical model order, up to }1+o(1)\\\hline
1\ll d\ll T & d\\
T\ll d\ll\ln n & T\\
d\sim c\ln n,\quad 0<c<\infty &(c+1)T\\
d/\ln n\to\infty & P
\end{array}
\]
Here $x\ll y$ in the table means $x=o(y)$. The formula is asymptotic in relative error. When $T=o(P)$ it does not determine a second-order correction of size $T$.

\subsection{Why add the two terms?}
The probability that a fixed vertex misses all $s$ members of a branch is $e^{-qs}$. Taking $s$ just above $\ln d/q$ leaves few failures even after order $P$ trials. This explains $P$ and suggests a forward construction. For the short final part we start with a single vertex. To insert a branch before a suffix of size $s$, give each of its vertices a new neighbour and connect these neighbours by paths of length $O(\ln n)$. The total size grows by a factor $O(\ln n)$ per step. It can therefore accommodate nearly $T$ steps before reaching order $n$. The degree requirement imposes a separate ceiling.

We first bound the degree available to the last branches, then count the branches removed while the suffix is large, and finally bound the length of the remaining suffix. Section~\ref{front} shows that the first construction leaves an unexposed random graph. Section~\ref{back} gives the reverse construction in that graph using the extendability method of Glebov~\cite{gl} and Montgomery~\cite{mont}. Section~\ref{combine} combines the constructions. Section~\ref{chrom} compares the answer with the chromatic number.

\subsection{The degree ceiling}
\begin{lemma}
With high probability $\hd(G)\le(1+o(1))d$.
\end{lemma}
\begin{proof}
Fix $\varepsilon>0$. With high probability the vertices of degree at least
$(1+\varepsilon)d$ induce a forest. To see this, prescribe a cycle of length $s$
and condition on its presence. Beyond the $2s$ degree contributions from its
edges, the sum $Y$ of degrees at its vertices counts independent Bernoulli
trials with coefficients one or two. For $\theta>0$,
\[
   \EE e^{\theta Y}\le
   \exp\!\left(sd(e^{2\theta}-1)/2\right).
\]
Indeed the coefficients sum to at most $sn$ and $e^\theta-1\le(e^{2\theta}-1)/2$.
For small fixed $\theta$ the probability of $Y\ge(1+\varepsilon/2)ds$ is
at most $e^{-c_\varepsilon ds}$ by Markov's inequality. Summing over cycles
gives at most $\sum_{s\ge3}d^s e^{-c_\varepsilon ds}=o(1)$.

The last three branches of any model of order at least three contain a cycle by connectivity and
pairwise contact. Their vertices have degree at least the model order minus
three. This gives $\hd(G)\le(1+o(1))d$ with high probability.
\end{proof}

\subsection{Large suffixes}
A small branch could be chosen for its unusually good contacts. Testing several branches at once offsets the cost of specifying them. The calculation is the same convexity estimate used on the smaller side of the bipartite example in Proposition~\ref{bip}.

Fix $0<\delta<1/4$ and an absolute $C=128$. Take
$m=\lfloor \delta^2 P/(4C)\rfloor$. This tends to infinity since $q\ge p$.
Call a suffix of an ordered model \emph{large} if its union has order
$s\ge n/d^C$. 
\begin{lemma}\label{groups}
With high probability every large suffix having at least $m$ branches satisfies one of the following conditions.
\begin{itemize}\setlength\itemsep{2pt}
 \item Its first $m$ branches together use more than $(1-\delta)m\ln d/q$ vertices.
 \item The remaining suffix has fewer than $s d^{-\delta/2}$ vertices.
\end{itemize}
\end{lemma}
\begin{proof}Fix a set of $s$ vertices and assign its vertices to the first
$m$ branches or to the remainder. Call the first sizes $a_1,\dots,a_m$ and
the remainder size $u$. Every remaining vertex must touch every first branch.
By independence the probability is at most
\[
 \prod_{i=1}^m(1-e^{-q a_i})^u
 \le \exp\!\left(-u\sum_i e^{-q a_i}\right)
 \le \exp\!\left(-um\exp\!\left(-q\sum_i a_i/m\right)\right).
\]
Here the possible edges are disjoint for distinct pairs of a remaining vertex and a first branch. The last step uses convexity.
If both alternatives fail, this is at most
$\exp(-s m d^{-1+\delta/2})$. The choices number at most
$\binom ns(m+1)^s$. Their logarithm is $O_C(s\ln d)$, since $n/s\le d^C$
and $P=O(d)$ (use $q\le2p$ for $p\le1/2$ and $q=o(\ln d)$ otherwise).
But $m d^{-1+\delta/2}=\Omega_\delta(d^{\delta/2}/\ln d)$. Summing the resulting
geometric bound over all positive $s$ proves the claim. \end{proof}

\step{Apply the claim.}Read a model from the front in groups of $m$ while
the suffix is large and a full group remains. Groups of the first type consume
at most $P/(1-\delta)$ branches in total because the groups are disjoint.
Every group failing the first alternative reduces the remaining order to less than $d^{-\delta/2}$ times its previous value. Before the $j$th such group the order is at most $nd^{-(j-1)\delta/2}$, but is still at least $n/d^C$. Thus there are at most $2C/\delta+1$ such groups, including a possible last one that exhausts the model. Allowing one incomplete group, the number
accounted for is at most
\[
            \frac{P}{1-\delta}+(2C/\delta+2)m\le(1+3\delta)P .
\]
All further branches, if any, form a suffix on fewer than $n/d^C$ vertices.
The argument uses only the neighbour conditions. Connectivity becomes essential
when we bound the length of this last suffix.

\subsection{Small suffixes}
\begin{lemma}\label{smallsets}
With high probability, for every vertex set of size $1\le s\le n/d^{128}$,
writing $u=\ln(n/s)$, its number of edges is at most
\begin{equation}\label{eq13}
                  s\left(1+\frac{8\ln d}{u}\right).
\end{equation}
\end{lemma}
\begin{proof}
Indeed, put $z=8\ln d/u$. The probability of some such set for a given $s$
violating the bound is at most
\[
     (en/s)^s(ed s/n)^{(1+z)s}
     \le \exp\{s[1+u+(1+z)(1+\ln d-u)]\}\le d^{-4s}.
\]
Indeed, for a prescribed $s$-set take $k=\lceil(1+z)s\rceil$. If $k>\binom s2$ the event is impossible. Otherwise the chance of at least $k$ edges is bounded by
$\binom{\binom s2}{k}p^k\le(ed s/n)^k$. The base is below one. For the final exponent, $u\ge128\ln d$ gives $z\le1/16$ and
\[
  1+u+(1+z)(1+\ln d-u)=2-7\ln d+z(1+\ln d)\le-4\ln d
\]
for large $d$. Summing the geometric bound over $s$ proves \eqref{eq13}.
\end{proof}

\step{Connectivity forces shrinkage.}In a suffix of order $s$ with at least two
branches, let $s'$ denote the order after removing its first branch. By Lemma~\ref{suffix}, the suffix spans at least $s+s'-2$ edges. In the range of \eqref{eq13} we obtain
\begin{equation}\label{eq14}
                           s'\le 2+\frac{8s\ln d}{u}.
\end{equation}
Here $u\ge128\ln d$, so $s'/s\le1/4+1/16<1/2$ for $s\ge8$. Thus there are at most $O(\ln n)$ remaining branches. If $d>(\ln n)^2$, this is $o(P)$ because $P\ge d/\ln d\ge(\ln n)^2/(2\ln\ln n)$.

Suppose $d\le(\ln n)^2$. Until $u\ge\ln n/(\ln\ln n)^2$ the halvings take
$O(\ln n/(\ln\ln n)^2)=o(T)$ steps, since each halving adds at least $\ln 2$ to $u$. In the next range $u\ge\ln n/(\ln\ln n)^2$ and $s\ge\ln n$. Using $\ln d\le2\ln\ln n$ in \eqref{eq14} gives
\[
      s'/s\le \frac{2+16(\ln\ln n)^3}{\ln n}.
\]
Thus each removal leaving a nonempty suffix increases $u$ by $\ln(s/s')\ge\ln\ln n-O(\ln\ln\ln n)$. Since $u\le\ln n$, at most $(1+o(1))T$ such removals are possible. Below $\ln n$ the remaining halvings and the final bounded number of branches cost $O(\ln\ln n)=o(T)$. If a range is empty we simply skip it.

Adding the groups counted by Lemma~\ref{groups} and letting $\delta$ tend to zero gives the bound $(1+o(1))(P+T)$. Intersect this event with the degree bound to obtain the upper half of \eqref{eq12}. The proof makes no assumption on the relative sizes of consecutive branches.

\section{Building the initial branches}\label{front}
\begin{lemma}\label{pool}
Fix $0<\varepsilon<1/4$. With high probability we can build at least
$(1-\varepsilon)P$ branches and retain a pool of at least $\varepsilon n/4$
vertices, each adjacent to every branch. Conditional on the construction history,
all edges within the pool still have their original independent law.
\end{lemma}
\begin{proof}
\step{The procedure.}Let
\[
   s=\left\lceil (1+\varepsilon/8)\ln d/q\right\rceil,\qquad
   m=\left\lfloor (1-\varepsilon/2)P\right\rfloor.
\]
Starting with the entire pool, try $m$ times to withdraw $s$ vertices by a fixed
label rule, stopping if there are too few. Reveal the edges within the withdrawn
set. If a component of size at least $(1-\varepsilon/32)s$ exists, take one as the
next branch and discard the rest of the withdrawn set. Expose only the edges from
this branch to the remaining pool. Remove all vertices there missing the branch.
If the trial failed, discard only the withdrawn set. Unqueried pool edges retain
their law since the decisions use previously exposed edges alone.
More explicitly, condition on a particular history of queries and their answers. The next query set is then fixed, and the history has placed no restrictions on unqueried pairs. Each vertex discarded from the pool is removed permanently. Thus both endpoints of every pair inside the new pool were outside all withdrawn sets when those sets were queried. Induction gives the asserted conditional law, including after a failed trial.

\step{Losses.}Here $s\to\infty$ because $q=o(\ln d)$, and $qs\ge(1+\varepsilon/8)\ln d$. A failed
trial implies a cut with no crossing edge and both sides at least
$\varepsilon s/64$. Indeed either one component gives such a cut or we accumulate
smaller components until reaching that size. Its probability is at most
$2^s\exp(-c_\varepsilon q s^2)=o(1)$. This bound holds conditional on any history that reaches the trial. Count unattempted trials as zero failures. The expected number of actual failures is $o(m)$, hence their number is $o(P)$ with high probability.

Given success each remaining vertex is removed with probability at most
$\exp(-q(1-\varepsilon/32)s)\le d^{-1-\varepsilon/16}$. The total expected
loss to removals is at most $nm d^{-1-\varepsilon/16}=o(n)$ as $P=O(d)$.
The rounding contribution to $ms$ is $O(P)=o(n)$ since $q=o(\ln d)$, so $ms\le(1-3\varepsilon/8+o(1))n$. With high probability the total loss to removals is below $\varepsilon n/16$. On this event, even after subtracting all $ms$ planned withdrawals there is room left for $\varepsilon n/4$ survivors. Thus there cannot have been an early stop. After excluding the $o(P)$ failures we have at least $(1-\varepsilon)P$ branches. Each is connected and sees all earlier branches vertex by vertex because it came from the surviving pool. The same property holds for the final pool. We can restrict it to any prescribed number of vertices up to this lower bound using labels alone.
\end{proof}

This proves the desired lower bound whenever $T=o(P)$. For the other ranges
we will use a different operation. Starting at the last vertex, we must add a
new connected branch with a separate neighbour for every vertex already built.
The next section establishes an invariant allowing those neighbours and their
connecting paths to be chosen without blocking subsequent steps.
\section{Building the final branches in reverse}\label{back}
\begin{lemma}[Reverse construction]\label{reverse}
For $d=np\to\infty$ and $d\le(\ln n)^3$, with high probability $G(n,p)$ has
a dominating model of order $\lfloor(1-\varepsilon)\min\{d,T\}\rfloor$ for each
fixed $0<\varepsilon<1/4$.
\end{lemma}
Why build the suffix backwards? Adding one branch at the front only requires us to give each old vertex one new neighbour and to connect those neighbours. Iterating this idea poses two problems. A vertex retained early must still be able to acquire a neighbour near the end, and the paths used for one connection must leave room for later ones.

We use the extendability method of Glebov~\cite[Section~5.2]{gl} and Montgomery~\cite[Section~3.1]{mont}. We use the slack from~\cite[Definition~3.1]{mont} with two changes. The neighbourhoods are measured in a fixed base graph, whereas the retained edges may include edges from separate random graphs. Also, the expansion we prove at size $m$ is only $(D+16)m$. The sufficient hypothesis in~\cite[Lemma~3.3]{mont} asks for at least $|V(F)|+2Dm+1$ throughout $[m,2m]$. We give the tight-set argument under our size bound on $F$. The path construction adapts the two-tree argument of~\cite[Lemma~3.10]{mont}, with a fresh random edge in place of a uniform joining assumption. The numbering for~\cite{mont} is that of the preprint.

\subsection{A base graph and independent graphs for connections}
Fix $\varepsilon$ as in the lemma and put
\[
 D=\lfloor(1-\varepsilon/2)d\rfloor,\qquad
 m=\lfloor n^{1-\varepsilon/8}\rfloor,\qquad
 R_0=\lceil n^{1-\varepsilon/2}\rceil .
\]
Here $D$ bounds the degree used at a vertex, $m$ controls the number of choices at each end of a path, and $R_0=o(m)$ bounds both the retained order and the number of path requests.

Independently generate a base graph $H_0$ of edge probability $p_0=(1-\varepsilon/10)p$ and graphs $J_1,\ldots,J_{R_0}$ of edge probability $p_1=\varepsilon p/(10R_0)$ on the same vertex set. The union has independent edges of probability
$1-(1-p_0)(1-p_1)^{R_0}\le p$. Existence of a model is increasing under addition of edges, so a construction in this union suffices. Expose only $H_0$ initially.

\begin{lemma}[Expansion of the base]\label{base}
With high probability $H_0$ contains an induced graph $H$ on at least $(1-\varepsilon/10)n$ vertices such that, writing $\Gamma(U)=\bigcup_{x\in U}N_H(x)$,
\begin{equation}\label{eq15}
 |\Gamma(U)|\ge(D+16)|U|\qquad
 (U\subseteq V(H),\ 1\le |U|\le 2m).
\end{equation}
Here $\Gamma(U)$ can contain vertices of $U$.
\end{lemma}
\begin{proof}
\step{Minimum degree.}Repeatedly delete vertices of current degree below $(1-\varepsilon/4)d$, breaking ties by labels. If $r=\lfloor\varepsilon n/10\rfloor$ vertices are deleted, the first $r$ meet fewer than $r(1-\varepsilon/4)d$ base edges. Indeed, each such edge is counted when its first endpoint is deleted. For a fixed $r$-set the number of incident edges is binomial of mean
\[
 \mu=p_0\left(r(n-r)+\binom r2\right)
     =p_0r(n-(r+1)/2)\ge (1-\varepsilon/5)rd
\]
for large $n$. The gap is at least $\varepsilon rd/20$, hence at least $\varepsilon\mu/20$ since $\mu\le rd$. The binomial estimate \eqref{twosided} bounds the probability for that set by $2\exp(-\varepsilon^2\mu/1600)$. Even after multiplication by $2^n$ this tends to zero since $d\to\infty$. Take the surviving graph for $H$.

\step{From degrees to distinct neighbours.}Lemma~\ref{smallsets} applies to $H_0$ by coupling with $G(n,p)$, and the resulting inequalities pass to every induced subgraph. For $1\le s\le2m(D+17)$,
\[
 \ln(n/s)\ge(\varepsilon/8)\ln n-O(\ln\ln n)>128\ln d
\]
eventually, since $d\le(\ln n)^3$. Thus every such $s$-set spans at most $(1+\xi_n)s$ edges, for one $\xi_n=O_\varepsilon(\ln\ln n/\ln n)=o(1)$. This holds before any choice of a set in the surviving graph.

If \eqref{eq15} fails for $U$, then $W=U\cup\Gamma(U)$ has order at most $(D+17)|U|$. It contains every edge of $H$ incident with $U$, so
\[
 \begin{aligned}
  e(H[W])&\ge\sum_{x\in U}\dd_H(x)-e(H[U])
            \ge\big((1-\varepsilon/4)d-2\big)|U|,\\
  e(H[W])&\le (1+\xi_n)(D+17)|U|.
 \end{aligned}
\]
After division by $d|U|$, the lower bound tends to $1-\varepsilon/4$ and the upper one to $1-\varepsilon/2$, a contradiction.
\end{proof}

\subsection{Adding and removing leaves}
Fix a base graph satisfying Lemma~\ref{base}. Call a graph $F$ on a subset of $V(H)$ \emph{extendable} if it has maximum degree at most $D$ and, for every $U\subseteq V(H)$ with $|U|\le2m$,
\begin{equation}\label{eq16}
 g_F(U):=|\Gamma(U)\setminus V(F)|-(D-1)|U|
             +\sum_{x\in U\cap V(F)}(\dd_F(x)-1)\ \ge\ 0 .
\end{equation}
Only deliberately retained edges count in $\dd_F$. Some may come from the $J_i$, but none of those graphs is used to compute $\Gamma$. For $U\subseteq V(F)$ the inequality says that the number of available neighbours is at least $\sum_{x\in U}(D-\dd_F(x))$. Testing sets that also contain unused vertices is what lets us keep the inequality after introducing a new vertex.

A singleton with no edges is extendable. For nonempty $U$ the first term of \eqref{eq16} is at least $(D+16)|U|-1$ and the last is at least $-1$. Adding an edge between distinct existing vertices, if absent, only increases the slack on sets containing one or both ends. It is permitted whenever both endpoint degrees stay at most $D$.

\begin{lemma}[Leaf operations]\label{leaf}
Let $F$ be extendable with $|V(F)|\le10m$. Every $v\in V(F)$ with $\dd_F(v)<D$ admits at least $D-\dd_F(v)$ choices of a vertex $y\in N_H(v)\setminus V(F)$ for which adjoining $y$ with the sole edge $vy$ preserves extendability. Conversely, deleting a leaf and its incident edge preserves extendability whenever that edge belongs to $H$.
\end{lemma}
\begin{proof}
\step{Which choices can fail?}For any candidate $y$ let $F^+$ denote the result of the addition. Then
\begin{equation}\label{change}
 g_{F^+}(U)-g_F(U)=
       \ind_{\{v\in U\}}-\ind_{\{y\in\Gamma(U)\}} .
\end{equation}
The new leaf contributes $1-1=0$ even when $y\in U$. The degree of $v$ increases by one, and we lose one available neighbour exactly when $y\in\Gamma(U)$. The slack is integral. Only a set $U$ with $|U|\le2m$, $g_F(U)=0$ and $v\notin U$ can forbid $y$. Call a set of size at most $2m$ with zero slack \emph{tight}.

\step{One set contains all obstructions.}No set with $m\le |U|\le2m$ is tight. Indeed \eqref{eq15} gives
\[
 g_F(U)\ge (D+16)|U|-10m-(D-1)|U|-|U|
           =16|U|-10m>0 .
\]
For tight $A_1,A_2$ their union consequently has order at most $2m$. The function $|\Gamma(U)\setminus V(F)|$ counts a union of fixed sets and is submodular. The other terms are additive over elements of $U$. Hence
\[
 0\le g_F(A_1\cap A_2)+g_F(A_1\cup A_2)
       \le g_F(A_1)+g_F(A_2)=0 .
\]
The union is again tight and therefore has size less than $m$. By finite induction the union $A$ of all tight sets avoiding $v$ is itself tight, avoids $v$, and has size less than $m$. The empty set is among them.

\step{Finding a leaf.}We can apply \eqref{eq16} to $A\cup\{v\}$. Subtraction gives
\[
 0\le g_F(A\cup\{v\})-g_F(A)
   = |N_H(v)\setminus(V(F)\cup\Gamma(A))|+\dd_F(v)-D .
\]
Every vertex counted here avoids the neighbourhood of each tight set missing $v$. By \eqref{change} every such choice works.

\step{Deletion.}For a leaf $y$ attached to $v$ along an edge of $H$, deletion reverses \eqref{change}. The new slack is no smaller, since $v\in U$ implies $y\in\Gamma(U)$. This is the point at which membership of the deleted edge in $H$ is essential.
\end{proof}

\subsection{Connecting two prescribed vertices}
\begin{lemma}\label{connectpath}
Suppose the current extendable graph $F$ has at most $R_0$ vertices. Let $x,y$ be distinct vertices of $F$ of degrees at most $D-2$, and let $h=\lceil\log_2 m\rceil$. Conditional on the base and the history of all previous requests, using one fresh graph $J_i$ we can add an $x,y$-path of length $2h+1$ whose interior avoids $V(F)$, except with probability at most $\exp(-p_1m^2)$. On success the result is extendable and each endpoint gains just one incident edge.
\end{lemma}
\begin{proof}
Use Lemma~\ref{leaf} to grow full binary trees of depth $h$ at $x$ and $y$, one leaf at a time. Fix all choices by the labels before exposing $J_i$. Each new vertex is outside the entire current graph, so the trees are disjoint. Each root needs two spare degrees, and the other tree vertices have degree at most three, permissible since $D\to\infty$. Each tree has $2^h\ge m$ leaves and fewer than $4m$ vertices. At every intermediate stage the order is below $R_0+8m<10m$, as required by Lemma~\ref{leaf}.

Let the history consist of $H_0$, the previously exposed $J_j$, and all choices made from these graphs. The occurrence of request $i$ and the two leaf sets are determined by this history. Conditional on it, all pairs across the leaf sets are independent trials of rate $p_1$ in $J_i$, even when some pairs were queried in other graphs. The probability of no crossing edge is at most $(1-p_1)^{m^2}\le e^{-p_1m^2}$.

Add one crossing edge between the two chosen leaves. Both had degree one, so this preserves the degree limit and can only increase the slack. Keep both root-to-leaf paths and prune all other tree vertices, deepest first, as in Figure~\ref{trees}. Each removed vertex is then a leaf whose incident edge is a base edge. By Lemma~\ref{leaf} every deletion preserves extendability. The crossing edge is never pruned. Exactly $2h$ new vertices remain, each of degree two, and only one child at each root.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.15cm,y=.69cm,>=Stealth,font=\small]
\foreach \x/\z in {0/1,8/-1}{
\foreach \y in {-1,1}{
\draw[ink!30] (\x,0)--(\x+\z,\y);
\foreach \a in {-.5,.5}{
\draw[ink!30] (\x+\z,\y)--(\x+2*\z,\y+\a);
\fill[ink!40] (\x+2*\z,\y+\a) circle(2pt);}
\fill[ink!40] (\x+\z,\y) circle(2pt);}
\draw[sea,thick] (\x,0)--(\x+\z,1)--(\x+2*\z,.5);
\foreach \a/\b in {0/0,1/1,2/.5}\fill[sea] (\x+\a*\z,\b) circle(2.6pt);}
\draw[rust,very thick] (2,.5)--node[above]{fresh edge}(6,.5);
\node[left] at (0,0) {$x$};\node[right] at (8,0) {$y$};
\end{tikzpicture}
\caption{One connection, illustrated at depth two. Retain the two dark root-to-leaf paths and their crossing edge. Prune the grey branches from the leaves inward. Their vertices become available again, and each endpoint spends just one unit of degree.}\label{trees}
\end{figure}

\subsection{Paying for all the connections}
\begin{proof}[Proof of Lemma~\ref{reverse}]
Set $k=\lfloor(1-\varepsilon)\min\{d,T\}\rfloor$. Start with a singleton as the last branch. Consider a step with $s$ retained vertices in the current suffix. Attach one distinct new base leaf to each of the $s$ old vertices by Lemma~\ref{leaf}. Order these leaves by label and apply Lemma~\ref{connectpath} to each consecutive pair, retaining each completed path before making the next request.

The $s$ leaves and the interiors of the $s-1$ paths form the new first branch. The path interiors avoid all previously retained vertices, including all $s$ leaves, and are mutually disjoint. Thus this branch is connected, even when $s=1$ and no path is needed. Every old vertex has its own neighbour in the new branch. All previous domination requirements are unchanged.

We check the bounds for every prefix of a run with no failure, so that they justify the very next operation.
\begin{itemize}
\item \emph{Degrees.} Each vertex has degree at most three when its branch is completed. An original leaf of that branch has one edge to the suffix and at most two path edges. An internal path vertex has degree two. Each later step increases the degree of an old vertex by exactly one. A new leaf about to serve as a path endpoint has already been used at most once, so its current degree is at most two. Thus old vertices can take their next leaf and both endpoints have room for two temporary children, since $k+5<D$ for large $n$.
\item \emph{Order.} The new retained order is exactly
\[
         s+s+2h(s-1)\le(2h+2)s .
\]
This also bounds the retained order at every partial step after pruning. Since $\ln(2h+2)=\ln\ln n+O(1)$ and $k\le(1-\varepsilon)T$, the retained order never exceeds
\[
   (2h+2)^k\le n^{1-\varepsilon+o(1)}<R_0.
\]
The temporary trees were accounted for separately in Lemma~\ref{connectpath}.
\item \emph{Fresh graphs.} In a step there are $s-1$ requests and $s$ new permanent leaves. Assign each request its left endpoint in this order. This assignment is injective within the step. In a later step the endpoints are newly attached leaves, so no endpoint is charged twice. Thus at most $R_0$ requests can be made, including a possible first failure.
\end{itemize}
For each $i$, the probability of reaching request $i$ and failing there is at most $e^{-p_1m^2}$ by the conditional estimate. Since
\[
    p_1m^2=(\varepsilon/10+o(1))d\,n^{\varepsilon/4},
\]
the sum over $i\le R_0$ is $o(1)$. Together with Lemma~\ref{base} this proves the reverse construction.
\end{proof}

\section{Combining the two constructions}\label{combine}
\begin{proof}[Completion of Theorem~\ref{typical}]
The upper bound was proved in Section~\ref{up}. For the lower bound fix $0<\varepsilon<1/4$ and first consider the ranges in which just one construction suffices.

If $d<\ln n/\sqrt{\ln\ln n}$, then $p\to0$, $P\sim d/\ln d=o(d)$ and $P=o(T)$ by monotonicity of $d/\ln d$. Indeed its value at the upper endpoint is asymptotic to $T/\sqrt{\ln\ln n}$. Consequently $\min\{d,P+T\}\sim\min\{d,T\}$, so Lemma~\ref{reverse} suffices. If $d>(\ln n)^2$, then $T=o(P)$ and $P=o(d)$, so Lemma~\ref{pool} suffices.

In the intervening range, first apply Lemma~\ref{pool}. Keep the first $n'=\lfloor\varepsilon n/4\rfloor$ survivors in label order. Conditional on the transcript, their graph has law $G(n',p)$. Here $d'=n'p\sim\varepsilon d/4$ and $d'\le(\ln n')^3$ for large $n$. Even at the lower endpoint $d/T\ge\sqrt{\ln\ln n}$, so $d'/T\to\infty$. In particular $P+T=o(d)$ in this range. As $\ln n'/\ln\ln n'\sim T$, Lemma~\ref{reverse} supplies $(1-\varepsilon-o(1))T$ further branches with high conditional probability. The bound is independent of the transcript. Every vertex of those branches sees each of the forward branches. Concatenating gives at least $(1-\varepsilon)P+(1-\varepsilon-o(1))T$ branches. Let $\varepsilon$ tend to zero. The estimates in the three ranges apply also along subsequences, so a sequence crossing between ranges causes no difficulty.
\end{proof}

\section{Colouring random graphs}\label{chrom}
\begin{corollary}
Under the hypotheses of Theorem~\ref{typical}, with high probability
\[
 \chi(G)=(1/2+o(1))P\le(1/2+o(1))\hd(G).
\]
If $d=o(\ln n)$, then $\chi(G)=o(\hd(G))$ with high probability.
\end{corollary}
\begin{proof}
For fixed $p$ the chromatic estimate is Bollob\'as's theorem~\cite{bo}. If $p\to0$, the bounds of {\L}uczak~\cite{lu} give $\chi(G)=(1+O(\ln\ln d/\ln d))d/(2\ln d)$ with high probability when $d\to\infty$. Since $q\sim p$, this is $(1/2+o(1))P$. We give the dense argument also for varying $p$ bounded away from zero, as the hypotheses permit $p\to1$. Passing to subsequences with a limit for $p$ then covers the full range.

\step{Lower bound.}For fixed $0<\varepsilon<1/4$ put
$s=\lceil(2+\varepsilon)\ln d/q\rceil$. The expected number of independent
$s$-sets is at most
\[
            (en/s)^s\exp(-qs(s-1)/2)=o(1).
\]
Indeed $n/s=O(d)$ in the stated range, so the logarithm divided by $s$ is at most $-(\varepsilon/2)\ln d+q/2+O(1)$, which tends to $-\infty$. The bound follows since
each colour class is independent.

\step{The upper bound when $p$ is bounded below.}
Put $s=\lfloor(2-\varepsilon)\ln d/q\rfloor$ and $N=\lceil n/(\ln n)^3\rceil$. Then $s\to\infty$ and $s=O(\ln n)$. We show that every $N$-set contains an independent $s$-set with high probability. On a fixed $N$-set count independent $s$-sets by $X$, with mean $\mu$. These are clique events in the complement. Let $\Delta$ sum their joint probabilities over ordered pairs with intersection at least two, including identical pairs. Grouping by intersection size yields
\[
 \frac{\Delta}{\mu^2}\le
 \sum_{i=2}^s \left(\frac{s^2}{N-s}\right)^i e^{q i(i-1)/2}.
\]
Indeed the chance that a uniform second set contains any prescribed $i$ vertices of the first is at most $(s/(N-s))^i$, and each shared pair saves a factor $e^q$. The logarithm of the summand is convex in $i$. At $i=2$ the summand is $n^{-2+o(1)}$ since $q=o(\ln d)$. At $i=s$ its logarithm is at most
\[
 s\big(-\ln n+O(\ln\ln n)+(1-\varepsilon/2)\ln d\big)
 \le -(\varepsilon/3)s\ln n .
\]
Thus $\Delta/\mu^2\le n^{-2+o(1)}$. Janson's inequality~\cite[Chapter~2]{jlr} gives $\pr(X=0)\le\exp(-\mu^2/(2\Delta))$, enough to sum over at most $2^n$ choices. Repeatedly remove an independent $s$-set as a colour class while at least $N$ vertices remain. The remaining vertices use at most $N=o(P)$ colours. This gives $\chi(G)\le n/s+N$ and proves the estimate on letting $\varepsilon$ decrease to zero.

Finally $P=o(d)$, so $\min(d,P+T)\ge P$ eventually. For $d=o(\ln n)$ we also have $P=o(T)$. To see this, use $P\sim d/\ln d$ and split at $d=\sqrt{\ln n}$. Below the split even $d=o(T)$, and above it $P/T\le (2+o(1))d/\ln n$. This proves the last assertion.
\end{proof}

\section{Open problems}
Can the linear bound $\chi(G)=O(\hd(G))$ asked for in~\cite{kwy} be proved without restrictions? The examples in Proposition~\ref{bip} are bipartite, so they obstruct a linear degeneracy bound while offering no obstruction to linear colouring.

Determine $m_t$. We have $(1-o(1))t\ln t\le m_t\le(2+o(1))t\ln t$. By Theorem~\ref{min}, a sequence beating coefficient one by a fixed amount cannot have order $o(t\ln^2 t)$.

What happens when $np$ stays bounded? The proof of the reverse construction needs a growing supply of neighbours at every retained vertex. It gives no asymptotic formula at bounded mean degree. At the other extreme, when $-\ln(1-p)$ is comparable to $\ln n$, the proposed size of a forward branch is bounded and rounding becomes significant. Determining the model order in this regime is a separate question.

Finally, can one find a dominating $K_t$-model deterministically in polynomial time at average degree $(2+\varepsilon)t\ln t$ for every fixed $\varepsilon>0$ and sufficiently large $t$? The factor four in Theorem~\ref{alg} comes from the score used to make the comparisons local.

\end{document}